\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[round,authoryear]{natbib}
\usepackage[hidelinks,hypertexnames=false,hyperfootnotes=false,pdfauthor={Tohid Atashbar}]{hyperref}
\newcommand{\maintitle}{Infinite Games with Stochastic Eventual Perfect Monitoring Need Not Have a Value for Bounded Borel Payoffs}
\newcommand{\mainsubtitle}{A Negative Answer to a Question of Arieli and Levy, with Exact Values and Conditions That Restore Determinacy}
\hypersetup{pdftitle={\maintitle. \mainsubtitle}}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\prog}[1]{\expandafter\nolinkurl\expandafter{\detokenize{#1}}}  
\makeatletter   
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\one}{\mathbf 1}
\newcommand{\lval}{\underline v}
\newcommand{\uval}{\overline v}
\newcommand{\B}{\mathsf B}
\newcommand{\G}{\mathsf G}
\newcommand{\ct}{\mathsf C}
\newcommand{\st}{\mathsf S}
\newcommand{\ip}{\mathcal I}
\allowdisplaybreaks[2]
\title{\vspace{-3em}\maintitle\\[0.6ex] \large \mainsubtitle}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the
author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version 1.0, 25 December 2026\\[1.2ex] {\normalsize This is ongoing work. For the most recent version, check}\\ {\small\url{https://github.com/tatashbar/nondeterminacy-stochastic-eventual-perfect-monitoring}.}}

\begin{document}
\maketitle

\begin{abstract}
\noindent Arieli and Levy (2015) proved that two-player zero-sum infinite games with stochastic eventual perfect monitoring (SEPM) have a value when the payoff is the indicator of a Borel winning set, and left open in their Remark~2.17 whether this extends to arbitrary bounded Borel payoffs. We give a negative answer. It holds even without exogenous states, with finite action and signal alphabets, perfect recall, disclosure of every action to both players within four stages, and a Baire class one payoff that takes only three values. The first construction, with overlapping observations of random matrices, has the exact lower and upper values $498356/959375$ and $4678/7675$; their difference exceeds $0.09$. A second construction, with additive authenticated bits, immediate observation for one player and a five-stage delay for the other, has the exact values $7/12+1/(6(2^m-1))$ and $2/3$ for every $m\ge2$. An appendix gives a third construction, with stochastic states and encrypted keys, and an explicit bound for its gap. We also identify, for finite or countable signal sets, conditions that restore determinacy: both players eventually learn the play and all signals; or they learn the play and all signals except those of finitely many stages; or, at arbitrarily late stages, both players know the past play up to a small error. The second construction, with its values and with strong SEPM, has been formalized in Coq. The first and the third construction and the determinacy results are not formalized; they are proved in the text only.
\end{abstract}


\section{Introduction}\label{sec:intro}
For a two-player zero-sum infinite game with bounded payoff $u$, define
\[
 L=\sup_\sigma\inf_\tau \E_{\sigma,\tau}u,
 \qquad U=\inf_\tau\sup_\sigma \E_{\sigma,\tau}u .
\]
The game is determined, or has a value, if $L=U$. Both players may use arbitrary behavioral strategies and have perfect recall. Borel games with perfect information are determined \citep{martin1975}, and so are Blackwell games, in which the players move simultaneously and see all past moves \citep{martin1998}. \citet{shmaya} studied games in which each player sees the past only partially, but every action becomes known to both players after finitely many stages, and proved that they are determined when the payoff is the indicator of a Borel winning set. \citet{arieli} extended this theorem to stochastic private signals, under a condition that they call stochastic eventual perfect monitoring (SEPM). In Remark~2.17 of their author manuscript they leave open whether it holds for bounded Borel payoffs. For deterministic monitoring the question was asked by \citet[Section~6]{shmaya}, and there the answer is yes \citep{atashbar}. We show that for stochastic monitoring the answer is no.

\citet[Section~4]{arieli} also show that a weaker condition, which only asks that any two different plays induce mutually singular laws of each player's signals, does not guarantee a value, even for a Borel winning set. Their example blurs the signals of one player in an endurance game of \citet[Section~2]{shmaya}. In our examples the stronger condition holds, and it is the payoff that is not the indicator of a set.

\begin{theorem}[Disclosure within four stages, no states]\label{th:matrix}
There is a two-player zero-sum sequential game satisfying Definitions~2.1 and~2.6 of \citet{arieli} (with the winning set replaced by a payoff function), with fixed finite alphabets, no stochastic states, perfect recall and a payoff on action histories taking the values $0,3/8,1$. Each physical action is disclosed to each player within four subsequent stages; the minimizing player may observe the entire physical past before every move. Its exact lower and upper values are
\[
 L=\frac{498356}{959375},\qquad U=\frac{4678}{7675},\qquad
 U-L=\frac{86394}{959375}>\frac9{100}.
\]
The payoff is Baire class one. A version with states also satisfies Definition~2.12 of \citet{arieli} for all pairs of admissible beliefs on Nature.
\end{theorem}

\begin{theorem}[Authenticated bits]\label{th:intro}
For every $m\ge2$, there is a game without states, with finite alphabets, perfect recall, strong SEPM and a Borel payoff taking the values $0,1/2,1$, whose exact lower and upper values are
\[
 L=\frac7{12}+\frac{1}{6(2^m-1)},\qquad U=\frac23.
\]
One player observes all actions before the next stage, and the other learns every action within five stages. The gap $\frac1{12}-\frac1{6(2^m-1)}$ is positive for every $m\ge2$ and tends to $\frac1{12}$ as $m\to\infty$.
\end{theorem}

We write \emph{strong SEPM} for the condition of Definition~2.6 of \citet{arieli}, and of Definition~2.12 for games with states, to distinguish it from their weaker condition, which separates single plays only. The payoffs in both theorems take three values. This is the smallest possible number: a payoff with two values is a positive affine transformation of an indicator, and has a value by the theorem of Arieli and Levy.

The examples use private signal noise that is renewed in every round. They do not use physical states that stay hidden. A player can certify information that is consistent from one round to the next, and the realization of his private signal does not become public. The payoff depends on the physical play only, and both players recover the whole physical play.

\paragraph{Organization.}
Section~\ref{sec:model} recalls the model. Section~\ref{matrix:sec} proves Theorem~\ref{th:matrix} with overlapping row and column observations. Sections~\ref{sec:game} to~\ref{sec:gap} prove Theorem~\ref{th:intro} by a different mechanism, additive authentication. Section~\ref{sec:disc} compares the examples with the known theorems. Section~\ref{bd:sec} gives positive determinacy results. Section~\ref{sec:how} describes how the work was carried out and which statements are formalized. Appendix~\ref{mod:sec} gives a third mechanism, with stochastic states. The table lists the constructions.
\begin{center}
\small
\begin{tabular}{>{\raggedright}p{.30\linewidth}>{\raggedright}p{.31\linewidth}>{\raggedright\arraybackslash}p{.29\linewidth}}
\toprule
Construction & Disclosure & Gap\\
\midrule
Overlapping matrices (Section~\ref{matrix:sec}) & at most 4 stages; without or with states & $86394/959375>0.09$ (exact)\\[2pt]
Authenticated bits (Sections~\ref{sec:game} to~\ref{sec:gap}) & at most 5 stages; without states & $1/12-1/[6(2^m-1)]$ (exact)\\[2pt]
Modular keys (Appendix~\ref{mod:sec}) & two rounds; with states; alphabets depend on the stage & $1271/14336$ (lower bound)\\[2pt]
Branching binary keys (Appendix~\ref{mod:sec}) & two rounds of growing length; with states; fixed alphabets & $5/56-(3/7)(4/5)^{32}$ (lower bound)\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Eventual perfect monitoring.} For deterministic eventual perfect monitoring every bounded Borel payoff has a value \citep{atashbar}; the examples here show that this does not extend to stochastic signals. \citet[Chapter~7]{solan} presents Shmaya's theorem and lists the bounded Borel case as open. For games that are not zero-sum, approximate Nash equilibria can fail to exist even under deterministic eventual perfect monitoring \citep{atashbarnon}. That is a different question, and the examples here do not bear on it.

\paragraph{Hidden types and late stops.} That a zero-sum game can fail to have a value when one player has a type that the other never learns has been known at least since \citet{sorin1984,sorin1985}; see also \citet{rv2000}, \citet{arieli2011} and \citet{castellon}. The comparison of a late stop with no stop at all, which we use for both bounds, is the argument in the endurance games of \citet[Section~2]{shmaya} and in the examples of \citet[Section~2]{gimbert}; there the moves or the state stay hidden from a player. \citet[Section~6]{shmaya} notes that eventual monitoring of the payoff alone does not suffice for a value, and adapts for this an example that he attributes to Rosenberg and Vieille; see \citet{rv2000}. Here the payoff depends on the physical play alone, and both players learn the whole physical play.

\paragraph{Authenticated bits.} The signals of Section~\ref{sec:game} are built from the authenticated bits of \citet{nielsen}, a tool of two-party computation in cryptography; see Section~\ref{sec:link}. The idea that a player can prove that he is informed without revealing what he knows appears in \citet{epsen}, who compares it with zero-knowledge proofs.

\section{The model}\label{sec:model}
We recall the model of \citet{arieli}. The sets $A_n$ of actions at stage $n\in\N$ are finite, $H_n=\prod_{k<n}A_k$ and $H_\infty=\prod_nA_n$. Player~1 moves at odd stages and maximizes the payoff; player~2 moves at even stages and minimizes it. In Section~\ref{matrix:sec} and Appendix~\ref{mod:sec} we call them Max and Min. Before stage $n$, given the past actions $h\in H_n$, a pair of signals $(\theta^1_n,\theta^2_n)$ is drawn from $\eta_n(h)\in\Delta(\Theta^2)$. The draw is new at every stage: given $h$, it is independent of all earlier signals. The signal $\theta_n^i$ is told to player~$i$ privately; $\Theta$ is a standard Borel space. A behavioral strategy of player~$i$ is a sequence of measurable maps from $(\theta^i_1,\dots,\theta^i_n)$ to $\Delta(A_n)$, for the stages $n$ at which he moves. A profile $(\sigma,\tau)$ induces a law $\Prb_{\sigma,\tau}$ on $H_\infty\times\Theta^\infty\times\Theta^\infty$.

In the version for stochastic games (Definitions~2.10 to~2.12 there) there are also finite state sets $S_n$. Before stage~$n$ Nature draws a state $z_n\in S_n$ from a kernel $q_n(\cdot\mid z_1,a_1,\dots,z_{n-1},a_{n-1})$, then the pair of signals is drawn from $\eta_n(z_1,a_1,\dots,z_{n-1},a_{n-1},z_n)$, and then the player who moves chooses $a_n$. The players are not told the states except through their signals. Here $H_\infty=\prod_n(S_n\times A_n)$, and the payoff is a function on this set. In both versions we call the sequence of actions, and of states if there are any, the \emph{physical history}; it does not contain the signals.

For $h\in H_n$ let $\eta^i(h)$ be the law of $(\theta^i_1,\dots,\theta^i_n)$ when these signals are drawn independently from the kernels along $h$, and for $\rho\in\Delta(H_n)$ let $\eta^i(\rho)$ be the corresponding mixture. \emph{Perfect recall} (Assumption~2.2 there) requires, for every $n$ and $i=1,2$, that $\eta^i(\rho)\perp\eta^i(\rho')$ whenever the projections of $\rho,\rho'\in\Delta(H_n)$ to player~$i$'s own actions are mutually singular. With states, $h$ includes the states up to and including the current one.

\emph{SEPM}, or \emph{strong SEPM} (Definition~2.6 there), is the following condition: if two profiles $(\sigma,\tau)$, $(\sigma',\tau')$ induce mutually singular laws on $H_\infty$, then for $i=1,2$ they induce mutually singular laws of player~$i$'s complete signal sequence. An admissible belief on Nature replaces each state transition by its conditional law on any subset of positive probability at that history (Definition~2.11). In games with states the condition is required for both players, for every pair of profiles together with every pair of admissible beliefs on Nature (Definition~2.12). If all state sets are singletons there is only one belief on Nature, and the two definitions agree.

The payoff is a Borel function $u:H_\infty\to[0,1]$. We put $\lval=\sup_\sigma\inf_\tau\E_{\sigma,\tau}u$ and $\uval=\inf_\tau\sup_\sigma\E_{\sigma,\tau}u$, over all behavioral strategies, and also write $L=\lval$ and $U=\uval$.

\section{Overlapping-matrix construction}\label{matrix:sec}
We first treat a simple case with $K=24$, a fair initial bit, digits in $\{0,1,2\}$ and the exact values $41/96$ and $1/2$. Section~\ref{matrix:variant} treats a family of parameters with the same protocol and proves Theorem~\ref{th:matrix}. The protocol is the same whether the data are chosen by Nature or by the minimizing player, except for the indicated timing of the data. In the state-free game all variables tested for payoff are actions.
\subsection{Why overlapping observations help}

Imagine a player who sees a fair private bit and can later establish its value. Call its two realizations $\G$ and $\B$. Min may stop first in any round. If Min continues, Max may stop. At a stop the $\G$ type would like to receive one if Min stopped and a lottery of mean $2/3$ if Max stopped. The $\B$ type receives little on stopping. Perpetual play pays $1/3$ for either type.

Against a known Min rule, Max on $\G$ can set a late deadline, capturing almost every finite Min stop while still collecting the lottery if Min waits forever. Against a fixed Max rule, Min can compare waiting forever with stopping so late that almost every finite Max stop has already occurred. The two comparisons put opposite pressures on the probability that Max ever stops on $\G$.

The challenge is to make the distinction enforceable by a payoff on physical histories, which both players eventually learn. We use a private signal index at each round. A chosen permutation assigns the index a label. The label can be kept constant without disclosing it. A change of label makes one required report depend on a matrix entry missing from both successive observations. All reports can be checked from the physical history alone. No hidden index is used by the payoff or by any later transition kernel.

\subsection{Two games with the same reports}\label{matrix:rules}

Fix $K=24$, let $[K]=\{0,\ldots,K-1\}$, and put $q=1/K$. Write $\ip=\{0,1\}$ and $J=\{0,1,2\}$. A round uses data
\[
 Z_t=(M_t,D_t,d_t)\in [K]^{\ip\times\ip}\times[K]^{\ip}\times J.
\]
Here $M_t$ is a two-by-two matrix, $D_t$ a vector of two numbers, and $d_t$ a ternary digit. We use $\oplus$ for addition modulo two. An initial singleton move by Max at stage 1 puts Min at stage $2t$ and Max at stage $2t+1$ for round $t\ge1$.

\paragraph{Source of the data.}
In the stochastic game the state at stage $2t$ is $Z_t$, drawn uniformly from the displayed product independently at each round. All other states are singletons. Min chooses a flag $c_t\in\{\ct,\st\}$ for continue or stop. Min is given no current state information before choosing the flag. In the game without states Min chooses $(c_t,Z_t)$ as a single action. Min is free to correlate all its components and to use the entire remembered past. The rules below apply to both games.

\paragraph{Signals.}
At the start of round $t$, that is, before stage $2t$, both players are told the entire physical record of round $t-2$ if $t\ge3$: the data $Z_{t-2}$, the flag $c_{t-2}$ and Max's whole action. Min may additionally be told the complete physical history of all earlier stages before every stage; the proof below works with or without this additional deterministic information. Immediately before Max's move, the flag $c_t$ is announced to Max. At this stage a fresh fair private bit $I_t$ is drawn for Max, independently of all earlier draws and of the current data and flag. Max receives
\begin{equation}\label{matrix:obs}
 I_t,\qquad M_t(1-I_t,\cdot),\qquad D_t(1-I_t),\qquad
 M_{t-1}(\cdot,1-I_t),
\end{equation}
where the last component is omitted at $t=1$. The digit $d_t$ is absent. At every stage each player is reminded of its own action at the immediately preceding stage if it acted then. All other signal components are constant. Missing fields are padded by fixed symbols.

In particular the column in \eqref{matrix:obs} is selected using the \emph{current} bit. The earlier bit does not enter the new signal kernel. Everything needed to draw \eqref{matrix:obs} is a function of the physical history and fresh signal randomness. In the version without states even the current matrix is part of a preceding action when the draw occurs.

\paragraph{Max's action.}
Max submits a flag $a_t\in\{\ct,\st\}$, a bit $s_t$ defining the permutation $\pi_t(i)=i\oplus s_t$, a report of two entries from $[K]$, a number $k_t\in[K]$ and a digit $e_t\in J$. In round~1 the submitted bit is ignored and we put $s_1=0$. The two entries at $t=1$ are ignored. At $t\ge2$ the report must give the entries of $M_{t-1}$ at the two positions
\begin{equation}\label{matrix:pair}
 P_t=\{(i,j)\in\ip^2:\ \pi_{t-1}(i)\ne\pi_t(j)\},
\end{equation}
in increasing row order. This test applies also on a stopping round. No validation message is sent. Max acts even when Min has just stopped.

\paragraph{Payoff.}
Let $H$ be the first round with either flag $\st$, with $\inf\varnothing=\infty$. Min has priority if both flags are $\st$. If a required matrix report through $H$ is wrong, the payoff is zero. This includes \emph{every} report when $H=\infty$. Otherwise the rule is as follows.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Condition & $u$\\
\midrule
$H=\infty$ & $1/3$\\
$H<\infty$ and $k_H\ne D_H(s_H)$ & $0$\\
$H<\infty$, correct number and $c_H=\st$ & $1$\\
$H<\infty$, correct number and $c_H=\ct$ & $\one_{\{d_H\ne e_H\}}$\\
\bottomrule
\end{tabular}
\end{center}
The coordinate $s_H$ is the index with label zero. A number and a digit are always included in the action. They have no effect before stopping. The full infinite protocol, including the disclosures, continues after $H$ with subsequent choices immaterial to the payoff.

\begin{proposition}\label{matrix:monitor}
Both protocols satisfy perfect recall and strong stochastic eventual perfect monitoring. Their payoffs are Baire class one on physical histories.
\end{proposition}
\begin{proof}
For every history $h\in H_n$ (with states: for every history up to and including the current state) the signals of player~$j$ through stage $n$ contain, surely, all his own actions in $h$, by the reminders. So his own actions are a function of these signals which does not depend on the law of $h$. If two laws on histories have mutually singular projections to his own actions, these projections have disjoint supports, and the preimages of the supports separate the two laws of his signals. This is Assumption~2.2 of \citet{arieli}.

Each physical round $t$ appears in each player's signal at stage $2t+4$. The initial dummy move is fixed. Reading these fields gives a single continuous recovery map $\varphi_j$ for each player $j$, using fixed defaults for malformed fields.

Let $P,P'$ be the two full laws for arbitrary profiles and, in the state version, arbitrary beliefs $\widehat q,\widehat q'$ of their Definition~2.11. Such beliefs may condition each state transition on any subset of positive probability at the given history. The recording rule holds pathwise under both laws. For the projection $\mathrm{pr}$ to physical histories and the projection $\mathrm{pr}_j$ to player~$j$'s signals,
\[
 \mathrm{pr}_*P=(\varphi_j)_*(\mathrm{pr}_j)_*P,\qquad \mathrm{pr}_*P'=(\varphi_j)_*(\mathrm{pr}_j)_*P'.
\]
If a Borel set $A$ has physical probabilities one and zero respectively, $\varphi_j^{-1}(A)$ has those same two probabilities under the signal laws. This proves the full implications for each $j$ without a restriction on either strategy profile. Since the disclosure holds for every history, the same argument applies to the mixtures $\eta^j_\infty(\mu)$, $\mu\in\Delta(H_\infty)$, of the signal laws along fixed plays.

For each $n$ compute the payoff through round $n$, paying $1/3$ on pending paths with all reports valid so far. This is a continuous cylinder function. Each path either has its outcome settled at a finite round or stays valid and pending forever. Pointwise convergence follows. Each of the three possible payoffs occurs.

The proof uses only the reminders and the disclosure of round $t$ before stage $2t+4$. So it also covers the case in which Min is told all earlier stages, and the games of Section~\ref{matrix:variant}, where only the law of $I_1$, the size $K$, the alphabet of the digits and the payoffs are changed.
\end{proof}

\subsection{What the observations permit}\label{matrix:private}

The proof uses the random variables and events
\[
 b_t=\pi_t(I_t), \qquad \G=\{I_1=1\},\qquad \B=\{I_1=0\}.
\]
Each event has probability $1/2$. The bit $b_1=I_1$ is fixed before Max can make a nontrivial choice. These variables are only for the analysis and Max's decisions.

\begin{lemma}[Preserving a label]\label{matrix:maintain}
Max can keep $b_t=I_1$ and make every matrix report correctly. On $\G$ this also gives the correct stopping number. Whenever $b_t\ne b_{t-1}$, the report requires precisely one entry outside the union of the observed row and column.
\end{lemma}
\begin{proof}
Use $s_t=I_t\oplus I_1$. By the time of the report at $t\ge2$, Max has seen row $1-I_{t-1}$ and column $1-I_t$ of $M_{t-1}$. The complement of their union is the single position $(I_{t-1},I_t)$. For \emph{any} choices of permutations,
\[
 (I_{t-1},I_t)\in P_t\quad\Longleftrightarrow\quad b_{t-1}\ne b_t.
\]
Consequently a constant label allows both requested entries to be read directly. Also $s_t=1-I_t$ exactly when $b_t=1$. In that case \eqref{matrix:obs} supplies $D_t(s_t)$.
\end{proof}

For example, with $I_{t-1}=0$ and $I_t=1$ the missing position is $(0,1)$. Keeping the label requires different permutations, so the two diagonal entries are requested. Using the same permutation twice requests the two off-diagonal entries, including $(0,1)$. A change of label is always legal.

\subsubsection{A bound against arbitrary Max strategies}

For $m\in\{1,2,\ldots,\infty\}$, let $\tau^m$ continue until round $m$ and then stop, or continue forever if $m=\infty$. These rules ignore all signals. In the game without states, at every round Min also samples $Z_t$ from the uniform product independently of everything earlier. Continue the product sampling after stopping. Thus under each of these rules the two versions have the same independent data for the tests below. Uniformity of the data is only needed under these particular rules. Min ignores any extra monitoring information in these probes.

\begin{lemma}[First attempted guess]\label{matrix:risk}
For any behavioral strategy of Max,
\[
 \E_{\sigma,\tau^\infty}[u\mid\B]\le 1/3,\qquad
 \E_{\sigma,\tau^m}[u\mid\B]\le q\quad(m<\infty).
\]
Under any of these rules, for $i\in\{0,1\}$ and every $t$,
$\E[u\one_{\{H=t,\,c_t=\ct\}}\mid I_1=i]\le\frac23\,\Prb(H=t,\,c_t=\ct\mid I_1=i)$.
\end{lemma}
\begin{proof}
Work first on $\B$. Let $R$ be the minimum of $H$ and the first label change date, with the usual convention for infinity. Split the event $\{R=t\}$ for each finite $t$ into the part with a change at $t$ and the part without one.

In the change case a positive payoff requires guessing $M_{t-1}(I_{t-1},I_t)$. In the other case $b_t=0$ and a positive payoff requires guessing $D_t(I_t)$. Treat a simultaneous change and stop by the matrix test alone. A wrong report is fatal even if there is never a subsequent stop.

To check the selection of the date, first fix $t$ and the indices through $t$. Realize the behavioral randomizations using independent uniform draws and the prescribed action probabilities. In the change case freeze all primitive draws through Max's action at $t$ except the specified matrix entry. As this entry varies, neither observation of the matrix in \eqref{matrix:obs} changes. The latest public release is round $t-2$. The opposing flags are predetermined, and subsequent data through $t$ do not depend on this entry. Hence all of Max's signals and choices through the report, including whether this is the first change at or before stopping, are unchanged. The entry is uniform over $[K]$. In the other case freeze all draws except the specified vector entry. Exactly the same invariance holds since Max sees only the other entry. The argument works for each choice of the indices, including after fixing $I_1=0$. We have not conditioned on the success of the test.

On each part of $\{R=t\}$ the probability of a correct required guess is therefore $q$ times the probability of that part. Summing disjoint events gives
\begin{equation}\label{matrix:riskineq}
 \E[u\one_{\{R<\infty\}}\mid\B]\le q\,\Prb(R<\infty\mid\B).
\end{equation}
When $m<\infty$, $R\le m$. Against perpetual continuation the remaining event $R=\infty$ pays at most $1/3$, and $q<1/3$. This proves both bounds.

Finally $d_t$ is uniform and independent of Max's information and current randomization under these Min rules. On $\{H=t,c_t=\ct\}$ the inequality $d_t\ne e_t$ is necessary for payoff one. Freezing all other draws gives the final assertion, separately for either initial bit and each date.
\end{proof}

\subsubsection{A comparison against arbitrary Min strategies}

Fix any Min strategy $\tau$. In a reference play Max always continues, preserves the label and makes the required matrix reports correctly. Use fixed dummy values for the ignored first report, $k_t$ and $e_t$. Let $T$ be the first round at which Min stops in this play, with value $\infty$ if Min never stops.

\begin{lemma}[Reference play]\label{matrix:reference}
The law of $T$ is the same conditional on $\G$ and on $\B$, including for an adaptive choice of data by Min. Max may change the reference action at the first stop or at a private deadline, keeping the same play up to that decision. Conditional on the initial bit and on the whole reference play, Max can obtain at a Min stop with label preserved the mean one on $\G$ and $q$ on $\B$, and at a Max-first stop with label preserved on $\G$ the mean $2/3$.
\end{lemma}
\begin{proof}
Couple the two initial bits. Draw independent fair bits $s_t$ for $t\ge2$, common to the two copies, and set $s_1=0$. In the copy with $I_1=b$ put $I_t=s_t\oplus b$. This realizes the right conditional law of the signals, since each new bit is fresh and fair. Use identical Min randomizations and identical exogenous data in both copies. Inductively the physical histories coincide. In fact Min sees the same history, chooses the same action, and the reported entries are the same functions of the data and permutations, regardless of which observations supplied them. In particular the argument covers Min choosing $Z_t$ strategically. This proves equality of the entire reference records and of $T$ in the coupling.

Use the reference actions until the round when Max first acts on a deadline or answers a Min stop. The current Min action has already been made. On $\G$ the stopping number is known. On $\B$ use a fresh independent uniform guess at a Min stop, which succeeds with probability $q$ for every value of the required number. On a Max-first stop choose $e_t$ freshly and uniformly, giving probability $2/3$ of a mismatch for any $d_t$. These private draws can be taken independent of the entire reference experiment, since they are unused there. This justifies the comparisons even when a later reference decision depends on earlier data. The comparison makes no assertion that the initial bit stays fair conditional on survival in a modified play.
\end{proof}

\subsection{The exact values}\label{matrix:values}

\subsubsection{An upper bound on the lower value}
Fix $\sigma$ without restriction. Conditional on $\G$ against $\tau^\infty$, write $r$ for the probability that Max stops at a finite round, counting stops even if some report is wrong. By Lemma~\ref{matrix:risk} and countable additivity over the first stopping date,
\begin{equation}\label{matrix:A}
 \E_{\sigma,\tau^\infty}u
 \le \frac12\left(\frac23r+\frac13(1-r)+\frac13\right)
 = \alpha(r):=\frac13+\frac r6 .
\end{equation}
For a finite $m$, let $r_m$ be the corresponding conditional probability of a Max stop strictly before $m$ against $\tau^\infty$. The two opposing rules $\tau^m,\tau^\infty$ have identical histories through round $m-1$ under common draws. Thus
\[
 \E_{\sigma,\tau^m}u\le
 \frac12\left(\frac23 r_m+1-r_m+q\right).
\]
The events defining $r_m$ increase to the event defining $r$. Taking an infimum over the finite probes bounds the payoff guaranteed by $\sigma$ by
\begin{equation}\label{matrix:B}
 \beta(r):=\frac12-\frac r6+\frac q2 .
\end{equation}
The limit is taken only in the probabilities $r_m$, all computed under the single profile $(\sigma,\tau^\infty)$; no continuity of the expected payoff in the strategies is used. For each $\sigma$ we now have
\[
 \inf_\tau\E_{\sigma,\tau}u \le \min\{\alpha(r),\beta(r)\}
 \le \frac{\alpha(r)+\beta(r)}2 = \frac5{12}+\frac q4=\frac{41}{96}.
\]

\subsubsection{A single strategy attaining this bound}
Set $r_*=(1+3q)/2=9/16$, the intersection of \eqref{matrix:A} and \eqref{matrix:B}. Max preserves the initial label and answers all stops as in Lemma~\ref{matrix:reference}. When Min continues in round one, Max on $\G$ stops immediately with probability $r_*$ and otherwise waits forever for Min. On $\B$ Max always waits for Min. On a continuation Max uses the fixed dummy fields of the reference play. This is behavioral. The only randomized stopping decision is made in round one.

For any fixed $\tau$, couple with its reference play. The initial bit and a fresh draw for the round-one stopping decision are independent of $T$. All unused terminal randomizations are fresh as well. The contributions can therefore be computed conditional on the following partition, omitting null events.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Reference event & Mean on $\G$ & Mean on $\B$ & Overall mean\\
\midrule
$T=1$ & $1$ & $q$ & $(1+q)/2$\\[2pt]
$1<T<\infty$ & $(2/3)r_*+1-r_*$ & $q$ & $\beta(r_*)$\\[2pt]
$T=\infty$ & $(2/3)r_*+(1-r_*)/3$ & $1/3$ & $\alpha(r_*)$\\
\bottomrule
\end{tabular}
\end{center}
The first mean in the last column is $25/48$. The other two are $41/96$. This proves $L=41/96$ against every opposing strategy.

\subsubsection{The upper value}
By \eqref{matrix:A}, Min's perpetual continuation with uniform data where applicable gives $U\le \alpha(1)=1/2$. Conversely fix an arbitrary $\tau$ and use its reference $T$. For an integer $n$, Max preserves the label, waits on $\B$, and on $\G$ stops at round $n$ if Min has continued through that round. Answer earlier or simultaneous Min stops as before. On $\G$ the conditional mean is one for $T\le n$ and $2/3$ for $T>n$. On $\B$ retain just the contribution from $T=\infty$. Hence
\begin{align*}
 \sup_\sigma \E_{\sigma,\tau}u
 &\ge \frac12\Prb(T\le n)+\frac13\Prb(T>n)+\frac16\Prb(T=\infty)\\
 &=\frac12-\frac16\Prb(n<T<\infty).
\end{align*}
The last probability decreases to zero by continuity from above. The deadline may depend on $\tau$ and the desired accuracy. This is precisely the order of quantifiers for $U$. We conclude that $U=1/2$. With $L=41/96$ this gives the gap $7/96$ for $K=24$.

\subsection{Finite horizons and the two threshold games}

The same construction locates the failure of two possible approximation arguments. All quantities below refer to either version of the game.

\begin{proposition}\label{matrix:cut}
Every truncation at $n\ge1$ rounds paying $1/3$ on a valid pending play has value $1/2$. For the infinite game put $W=\{u=1\}$ and $V=\{u\ge1/3\}$. Then
\[
 \operatorname{val}(\one_W)=\frac{1+q}{3}=\frac{25}{72},
 \qquad
 \operatorname{val}(\one_V)=\frac{1+q}{2}=\frac{25}{48}.
\]
\end{proposition}
\begin{proof}
For a truncation, Max uses the deadline $n$ on $\G$ and waits on $\B$. Under the reference coupling, $T\le n$ gives mean $(1+q)/2$ and $T>n$ gives $(2/3+1/3)/2=1/2$. Min always continuing with uniform data bounds the conditional means by $2/3$ and $1/3$ respectively, by the same first-guess argument up to $n$.

For $W$, Max stops at once on both initial bits, using the known number or a uniform guess and playing a uniform digit. This guarantees at least $(1+q)/3$. Against $\tau^\infty$ a win requires a finite stop. On $\G$ the win probability is at most $2/3$. On $\B$ it is at most $2q/3$. Indeed, a finite stop with every required report and number correct entails passing the first attempted guess, of probability at most $q$. For each fixed stopping date the current digit is independent of the stop and all checks through that date. Multiply by $2/3$ at each such date and sum.

For $V$, Max always waits, keeps the label and answers any Min stop. This guarantees at least $(1+q)/2$, since perpetual play now wins. The first-round Min stop with uniform data gives the reverse bound by the missing number on $\B$.
\end{proof}

Thus even the values of all finite truncations coincide here, yet the lower value falls strictly in the infinite game. Likewise
$u=(2/3)\one_W+(1/3)\one_V$, but weighting the two event values gives $175/432$, strictly below $41/96$. The two optimal event strategies make opposite choices about when to stop.

The construction works for every alphabet size $K\ge4$. For every such integer $K$, the same arguments with $q=1/K$ give
\[
 L=\frac5{12}+\frac1{4K},\qquad U=\frac12,\qquad
 U-L=\frac1{12}-\frac1{4K}>0.
\]
The requirement $q<1/3$ keeps the first guess unattractive relative to perpetual valid play on $\B$ and gives $r_*<1$.

\subsection{A family of parameters and a gap above 0.09}\label{matrix:variant}
Replace the initial fair bit by $\Prb(I_1=1)=p$ (all later bits remain fair), the perpetual payoff $1/3$ by $c\in(0,1)$ and the two digits by $d_t,e_t\in\mathbb Z/N\mathbb Z$. Let $K$ be arbitrary. At a Max-first valid stop the payoff is one if $d_t-e_t$ belongs to a fixed subset $S\subset\mathbb Z/N\mathbb Z$ with $|S|=aN$, zero otherwise. A fresh uniform choice of either digit makes the resulting success probability $a$, even conditional on the other digit. As before the digit $d_t$ has not been revealed before Max acts. Keep $q=1/K$, with $0<q<c<a<1$, and set
\[
 p=\frac{c-q}{1-a+c-q}, \qquad r_* = \frac{a-c}{1-c}.
\]
Both are in $(0,1)$ and $p(1-a)=(1-p)(c-q)$. Lemma~\ref{matrix:risk} is unchanged except that the bound against perpetual continuation on $\B$ is now $c$ and the Max-first factor is $a$. The reference coupling conditional on either initial bit is unchanged: from round two on choose common fair permutation bits and recover the indices by addition modulo two. Therefore $T$ remains independent of the initial type, now with probability $p$ of the good type.

\begin{proposition}\label{matrix:general}
For these parameters the exact values are
\[
 U=c+p(a-c),\qquad L=c+p(a-c)\frac{a-c}{1-c},\qquad
 U-L=\frac{p(a-c)(1-a)}{1-c}.
\]
These formulas hold in both the state-free and the stateful games, also when Min sees all earlier physical stages before each move.
\end{proposition}
\begin{proof}
Fix an arbitrary Max strategy and write $r$ for the probability of a finite Max stop, conditional on the good initial bit, against $\tau^\infty$ (perpetual continuation, with independent uniform data in the state-free game). The rules $\tau^\infty$ and $\tau^m$, used as in \eqref{matrix:A} and \eqref{matrix:B}, give the bounds
\[
 \alpha(r)=c+p(a-c)r,\qquad
 \beta(r)=p+(1-p)q-p(1-a)r.
\]
The bound $\beta$ is obtained by taking late finite Min stop dates, counting Max stops strictly before those dates; the associated probabilities increase to $r$. These two affine functions have opposite slopes and intersect at $r_*$ by the balancing identity. Thus the infimum against Min is at most $\alpha(r_*)$. A single Max strategy attains this bound: preserve the label, wait on the bad bit, and on the good bit stop at round one with probability $r_*$ if Min has continued, otherwise wait for Min. At a Min stop guess the unknown number uniformly on the bad bit. At a Max-first stop use an independent uniform digit. Conditional on reference $T=1$, the mean is $p+(1-p)q=U$; conditional on $1<T<\infty$ it is $\beta(r_*)$; conditional on $T=\infty$ it is $\alpha(r_*)$. Therefore $L=\alpha(r_*)$.

The rule $\tau^\infty$ gives $U\le \alpha(1)$. Against an arbitrary Min strategy use the reference strategy on the bad bit, including uniform guesses at a Min stop, and on the good bit stop at deadline $n$ unless Min already stopped. With $Q=\Prb(T<\infty)$ the payoff guaranteed by this strategy converges, as $n\to\infty$, to
\[
 p[a+(1-a)Q]+(1-p)[c(1-Q)+qQ]
 =c+p(a-c)
\]
by the balance condition. The expression for the finite deadline $n$ is smaller than this limit by exactly $p(1-a)\Prb(n<T<\infty)$, which tends to zero for the fixed Min strategy. All the reference calculations hold unchanged even if Min observes the entire past physical history: the two coupled reference physical histories coincide at every stage. The upper bounds use rules of Min that ignore extra information. This gives the claimed upper value and gap.
\end{proof}

For a concrete instance take $K=1000$, $c=3/8$, $N=25$ and $|S|=19$ (for example the residues $0$ through $18$), so $a=19/25$. Then $q=1/1000$, $p=187/307$, $r_*=77/125$, and exact rational arithmetic gives
\[
 L=\frac{498356}{959375},\qquad
 U=\frac{4678}{7675},\qquad
 U-L=\frac{86394}{959375}>0.09.
\]
The changes of parameters affect neither the reminders of a player's own actions nor the disclosure of round $t$ at stage $2t+4$. The proof of Proposition~\ref{matrix:monitor} therefore applies word for word and gives perfect recall and strong SEPM for both versions, for all pairs of profiles and, with states, all pairs of admissible beliefs. Every physical action is disclosed within four stages, and finite stage alphabets can be made fixed by padding inactive fields with ignored, publicly revealed entries. The payoff takes exactly the values $0,3/8,1$ and is Baire class one by the same finite-cylinder approximation. This proves Theorem~\ref{th:matrix}. We do not claim that this is the largest possible gap over all games with SEPM.

\begin{corollary}[Supremum within the balanced family]\label{matrix:sup}
The supremum of the exact gaps in Proposition~\ref{matrix:general}, over allowed parameters with finite alphabets, is $(5\sqrt5-11)/2\approx0.09016994$. It is not attained. We do not know whether other SEPM games have a larger gap.
\end{corollary}
\begin{proof}
Put $x=1-a$ and $y=\sqrt c$. For fixed $c$ and $a$, the gap increases strictly as $q\downarrow0$ and is therefore smaller than
\[
 \frac{c}{1-c}\frac{x(1-c-x)}{x+c}.
\]
For $0<x<1-c$, the derivative of the last quotient has the sign of $c(1-c)-2cx-x^2$. Its maximum occurs at $x=\sqrt c-c$. Substituting gives $y^2(1-y)/(1+y)$, whose derivative has the sign of $1-y-y^2$ for $0<y<1$. Thus the maximum is at $y=(\sqrt5-1)/2$, with value $y^5=(5\sqrt5-11)/2$. Taking integers $K\to\infty$ and rational $a$ tending to $1-y+y^2$ gives gaps converging to this supremum; the numbers $c$ and $p$ may be irrational, since they enter only as a payoff and as the law of a signal. Each member still has finite alphabets and the same four-stage disclosure.
\end{proof}

\section{Authenticated-bit construction}\label{sec:game}
Fix $m\ge2$. Let $F=\{0,1\}^m$ with coordinatewise addition modulo $2$, $F^*=F\setminus\{0\}$ and $\kappa=1/(2^m-1)=1/|F^*|\le\frac13$. (For $m=1$ we would have $\kappa=1$, and the bounds below would give no gap.) For $n\in\{0,1\}$ and $r\in F$ let $nr$ be $r$ if $n=1$ and $0$ if $n=0$. Sums of bits, also in \eqref{eq:u}, are taken modulo $2$. Note that $nr+n'r=(n+n')r$ and that $\{0,r\}$ is a subgroup of $F$.

\paragraph{Moves.} Stages $1$ and $3$ are dummy moves of player~1, with one action. At stage $2$ player~2 chooses $(r_0,w_0)\in F^*\times F$. For $j\ge1$, \emph{round $j$} consists of two stages:
\begin{itemize}[nosep]
\item stage $2j+2$: player~2 chooses $(b_j,w'_j,r_j,w_j)\in\{B,C\}\times F\times F^*\times F$;
\item stage $2j+3$: player~1 chooses $(t_j,x_j)\in\{A,C\}\times F$. We call $x_j$ his \emph{announcement}.
\end{itemize}
The players move for ever, also after the payoff has been decided. (The action sets can be made to depend only on which player moves: let player~1 choose from $\{A,C\}\times F$ and player~2 from $\{B,C\}\times F\times F^*\times F$ at all their stages, tell the components that are not mentioned above to both players at once, and let them have no influence on payoffs and signals. Where we prescribe a strategy, these components are constant.)

\paragraph{Signals.} Before every stage each player is told his own action of the preceding stage, if it was his. Player~2 is told every action of player~1 at once, that is, before the next stage, and nothing else; so she has perfect information about the play and no private signal. Player~1 is told, before stage~$3$,
\[
 n_0\in\{0,1\},\quad\Prb(n_0=1)=\tfrac23,\qquad\text{and}\qquad R_0=w_0+n_0r_0,
\]
and before stage $2j+3$, $j\ge1$,
\begin{equation}\label{eq:sig}
 n_j\in\{0,1\}\ \text{(a fair bit)},\qquad L_j=w'_j+n_jr_{j-1},\qquad R_j=w_j+n_jr_j,
\end{equation}
as well as $b_j$, $w'_{j-1}$ (if $j\ge2$) and $(r_{j-2},w_{j-2})$ (if $j\ge2$). The bits $n_0,n_1,\dots$ are independent. They are part of the signals of player~1 and are never told to player~2. Each pair of signals is thus drawn from a kernel that depends on the past actions only: $L_j$ and $R_j$ are functions of past actions and of the bit $n_j$, which is drawn afresh before stage $2j+3$ and occurs in no signal of another stage. No signal depends on an earlier signal except through the actions. (Given the whole play the bits $n_j$ need not be independent, since player~1's actions may depend on them. Lemma~\ref{lem:sepm} does not use such independence.)

\paragraph{Payoff.} Round $j$ is a \emph{stop} if $b_j=B$ or $t_j=A$, and otherwise a \emph{link}. Put
\begin{equation}\label{eq:y}
 y_j=x_j+w_{j-1}\quad\text{in a stop},\qquad y_j=x_j+w_{j-1}+w'_j\quad\text{in a link}.
\end{equation}
The announcement $x_j$ is \emph{valid} if $y_j\in\{0,r_{j-1}\}$, and then $e_j\in\{0,1\}$ is defined by $y_j=e_jr_{j-1}$. Let $T\le\infty$ be the first round that is a stop or has an invalid announcement. The payoff is
\begin{equation}\label{eq:u}
 u=\begin{cases}
 \frac12&\text{if }T=\infty,\\
 0&\text{if the announcement of round $T$ is invalid},\\
 c&\text{if it is valid and }b_T=B,\\
 \frac34c&\text{if it is valid, }b_T=C\text{ and }t_T=A,
 \end{cases}
\end{equation}
where, if $T<\infty$ and round $T$ is valid, $c:=e_1+\dots+e_T\in\{0,1\}$. The quantities $y_j,e_j,T,c$ are functions of the actions. So $u$ is a function on $H_\infty$; it is Borel, since each event $\{T=k\}$ and the payoff on it depend on finitely many actions. (It is even the pointwise limit of functions of finitely many actions, so no complexity of the payoff is behind the example.) We call this game $\Gamma_m$.

\begin{lemma}\label{lem:sepm}
$\Gamma_m$ has perfect recall and satisfies SEPM. Moreover, for each player the signals received up to and including those before stage $n+5$ determine all actions of the stages up to $n$, for every $n$ and under every profile.
\end{lemma}
\begin{proof}
The second statement can be read off from the list of signals: $r_j$ and $w_j$ are told to player~1 before stage $2j+7$, five stages after they were chosen, $w'_j$ before stage $2j+5$ and $b_j$ before stage $2j+3$; everything else is told before the next stage. These rules hold surely, for every sequence of actions. So for $i=1,2$ there is a Borel map $\varphi_i:\Theta^\infty\to H_\infty$ (constant on sequences that cannot occur) such that $\varphi_i(\theta^i_1,\theta^i_2,\dots)$ is the play. If two profiles induce laws $\mu\perp\mu'$ on $H_\infty$, choose a Borel set $D$ with $\mu(D)=1$, $\mu'(D)=0$. The event $\varphi_i^{-1}(D)$ has probability one under the first law of player~$i$'s signals and probability zero under the second. This is SEPM. For perfect recall note that for every $h\in H_n$ the signals $\theta_1^i,\dots,\theta^i_n$ include all actions of player~$i$ in $h$. So these are a function of the signals, whatever the law of $h$, and laws with mutually singular projections to own actions induce mutually singular laws of the signals.
\end{proof}

\section{Honest announcements and lies}\label{sec:link}
The announcement of round $j$ is \emph{honest} if $x_j=R_{j-1}$ in a stop and $x_j=R_{j-1}+L_j$ in a link. Player~1 can always make an honest announcement: when he moves in round $j$ he knows $b_j$, and he chooses $t_j$ himself, so he knows whether the round is a stop. By \eqref{eq:sig} and \eqref{eq:y}, an honest announcement gives
\begin{equation}\label{eq:honest}
 y_j=n_{j-1}r_{j-1}\ \text{ in a stop},\qquad y_j=(n_{j-1}+n_j)r_{j-1}\ \text{ in a link}.
\end{equation}
Hence it is valid, whatever player~2 has done, with $e_j=n_{j-1}$ in a stop and $e_j=n_{j-1}+n_j$ in a link. If all announcements up to the stop $T<\infty$ are honest, the sum telescopes and
\begin{equation}\label{eq:c}
 c=(n_0+n_1)+(n_1+n_2)+\dots+(n_{T-2}+n_{T-1})+n_{T-1}=n_0 .
\end{equation}

In the language of cryptography, $(n_j,R_j)$ is an authenticated bit in the sense of \citet{nielsen}: $R_j=w_j+n_jr_j$ is a message authentication code for the bit $n_j$, and player~2 holds the key $(r_j,w_j)$. That codes with a common $r$ can be added, so that player~1 can open the sum $n_{j-1}+n_j$ without opening either bit, is also used there. What we add is the chain of such bits with a new key in every round, and its use in a game in which all actions are disclosed.

\begin{lemma}[Lies are detected]\label{lem:lie}
Let player~2 choose all $r_j\in F^*$ and $w_j,w'_j\in F$ uniformly, independently of each other and of the past, and let her play a fixed sequence $(b_j)$. Let player~1 use any strategy. Conditionally on everything that player~1 knows when he moves in round $j$, and on his move, if his announcement is not honest then it is valid with probability at most $\kappa$.
\end{lemma}
\begin{proof}
Let $Z$ consist of $n_0,\dots,n_j$, the vectors $r_i,w_i$ for $i\le j-2$ and $w'_i$ for $i\le j-1$, the sequence $(b_i)$, and all of player~1's private randomization. Given $Z$, $r_{j-1}$ and $r_j$, the triple $(w_{j-1},w'_j,w_j)$ is uniform on $F^3$. Hence so is
\[
 \rho:=(R_{j-1},L_j,R_j)=(w_{j-1}+n_{j-1}r_{j-1},\ w'_j+n_jr_{j-1},\ w_j+n_jr_j).
\]
So $\rho$ is independent of $r_{j-1}$ given $Z$. Since $r_{j-1}$ is independent of $Z$, it is uniform on $F^*$ given $(Z,\rho)$. All signals that player~1 has received when he moves in round $j$ are functions of $(Z,\rho)$, by \eqref{eq:sig}, and so are, by induction, all his actions up to and including this move. (He may have used $R_{j-1}$ already in round $j-1$, and he may have lied before; this is covered.)

Let his announcement be the honest one plus $d\neq0$, where $d$ is a function of $(Z,\rho)$. By \eqref{eq:honest}, $y_j=d'+d$ with $d'\in\{0,r_{j-1}\}$. Since $\{0,r_{j-1}\}$ is a subgroup of $F$, $y_j$ belongs to it if and only if $d=r_{j-1}$. Given $(Z,\rho)$ this has probability at most $\kappa$.
\end{proof}

\begin{lemma}[Nothing is revealed]\label{lem:zk}
Suppose that player~1 always announces honestly and always plays $t_j=C$. Then, for every strategy $\tau$ of player~2, the first round $\beta\le\infty$ with $b_\beta=B$ is independent of $n_0$.
\end{lemma}
\begin{proof}
Up to the first $B$ all rounds are links. By \eqref{eq:honest} and \eqref{eq:y}, $x_j=w_{j-1}+w'_j+(n_{j-1}+n_j)r_{j-1}$. So before the first $B$, and until she moves in round $j$, player~2's information is a function of her own actions, of her randomization and of the bits $e_i=n_{i-1}+n_i$, $i<j$. The random variables $n_0,e_1,e_2,\dots$ are independent, because $n_1,n_2,\dots$ are fair, independent, and independent of $n_0$. Player~2's randomization is independent of all of them. Hence the event $\{\beta\le k\}$ is independent of $n_0$ for every $k$.
\end{proof}

\section{The gap}\label{sec:gap}
\begin{theorem}\label{th:main}
For every $m\ge2$ the game $\Gamma_m$ satisfies
\[
 \lval\le\tfrac7{12}+\tfrac\kappa6\qquad\text{and}\qquad\uval\ge\tfrac23 ,\qquad \kappa=\frac1{2^m-1}.
\]
In particular $\uval-\lval\ge\frac1{12}-\frac\kappa6>0$. For $m=2$ the two bounds are $\frac{23}{36}<\frac{24}{36}$.
\end{theorem}
\begin{proof}
\emph{Upper value.} Let $\tau$ be any strategy of player~2. Let $\sigma_*$ be the strategy of Lemma~\ref{lem:zk}, and for $K\ge1$ let $\sigma_K$ be the strategy that always announces honestly and always plays $t_j=C$, except that $t_K=A$ if $n_0=1$. Let $\beta$ be as in Lemma~\ref{lem:zk} for $(\sigma_*,\tau)$, $q_K=\Prb_{\sigma_*,\tau}(\beta\le K)$ and $q=\Prb_{\sigma_*,\tau}(\beta<\infty)=\lim_Kq_K$. Under $\sigma_K$ and $\sigma_*$ the play has the same law until player~1's move in round $K$, and given $n_0=0$ it has the same law for ever. Honest announcements are valid and give $c=n_0$ by \eqref{eq:c}. So if $n_0=1$ the payoff under $\sigma_K$ is $1$ if $\beta\le K$ and $\frac34$ otherwise, and if $n_0=0$ it is $0$ if $\beta<\infty$ and $\frac12$ otherwise. By Lemma~\ref{lem:zk},
\[
 \E_{\sigma_K,\tau}u=\tfrac23\bigl(q_K+\tfrac34(1-q_K)\bigr)+\tfrac13\cdot\tfrac12(1-q)\;\xrightarrow[K\to\infty]{}\;\tfrac12+\tfrac q6+\tfrac16-\tfrac q6=\tfrac23 .
\]
So $\sup_\sigma\E_{\sigma,\tau}u\ge\frac23$ for every $\tau$.

\emph{Lower value.} Let $\sigma$ be any strategy of player~1. For $N\in\{1,2,\dots,\infty\}$ let $\tau_N$ be the strategy of player~2 that chooses all $r_j,w_j,w'_j$ as in Lemma~\ref{lem:lie}, plays $b_N=B$ and $b_j=C$ for $j\ne N$ (always $b_j=C$ if $N=\infty$). Consider $(\sigma,\tau_\infty)$ and, for $i\in\{0,1\}$, the following three events, which partition $\{n_0=i\}$:
\begin{itemize}[nosep]
\item[$D_i$:] the announcement of some round $j\le T$ is not honest;
\item[$S_i$:] $T<\infty$, all announcements up to round $T$ are honest, and hence $t_T=A$;
\item[$I_i$:] $T=\infty$ and all announcements are honest.
\end{itemize}
Let $d_i,s_i,h_i$ be their probabilities, so $d_1+s_1+h_1=\frac23$ and $d_0+s_0+h_0=\frac13$. Consider the first announcement that is not honest. By Lemma~\ref{lem:lie} it is invalid with conditional probability at least $1-\kappa$, and then $T$ is that round and $u=0$. So $\E[u\one_{D_i}]\le\kappa d_i$. On $S_i$ we have $c=n_0=i$. Hence
\begin{equation}\label{eq:inf}
 \E_{\sigma,\tau_\infty}u\le\kappa d_1+\tfrac34s_1+\tfrac12h_1+\kappa d_0+\tfrac12h_0 .
\end{equation}
For finite $N$ let $d_i^N$ and $s_i^N$ be the probabilities, under $(\sigma,\tau_\infty)$, of the parts of $D_i$ and $S_i$ on which the first announcement that is not honest, respectively the stop, occurs in a round $j<N$. Then $d_i^N\uparrow d_i$ and $s_i^N\uparrow s_i$ as $N\to\infty$. The profiles $(\sigma,\tau_N)$ and $(\sigma,\tau_\infty)$ induce the same law of everything that happens before player~1 is told $b_N$, so these events have the same probabilities under $(\sigma,\tau_N)$. On the remaining part of $\{n_0=i\}$, of probability $\Prb(n_0=i)-d_i^N-s_i^N$, round $N$ is reached with honest announcements and is a stop by $B$. There $u\le1$. If $i=0$, then $u=0$ after an honest announcement by \eqref{eq:c}, and otherwise $u=0$ with conditional probability at least $1-\kappa$ by Lemma~\ref{lem:lie}. Hence
\[
 \E_{\sigma,\tau_N}u\le\kappa d_1^N+\tfrac34s_1^N+\bigl(\tfrac23-d_1^N-s_1^N\bigr)+\kappa d_0^N+\kappa\bigl(\tfrac13-d_0^N-s_0^N\bigr).
\]
The right side converges to $\kappa d_1+\frac34s_1+h_1+\kappa d_0+\kappa h_0$. Since $\inf_\tau\E_{\sigma,\tau}u$ is at most each of these quantities, it is at most the average of the last limit and \eqref{eq:inf}:
\begin{align*}
 \inf_\tau\E_{\sigma,\tau}u&\le\kappa d_1+\tfrac34s_1+\tfrac34h_1+\kappa d_0+\bigl(\tfrac14+\tfrac\kappa2\bigr)h_0\\
 &\le\tfrac34\cdot\tfrac23+\bigl(\tfrac14+\tfrac\kappa2\bigr)\tfrac13=\tfrac7{12}+\tfrac\kappa6 ,
\end{align*}
because $\kappa\le\frac34$ and $\kappa\le\frac14+\frac\kappa2$ for $\kappa\le\frac12$. Only probabilities of increasing events have been passed to the limit.
\end{proof}

The bounds are in fact the exact values.
\begin{proposition}\label{prop:sharp}
For every $m\ge2$, $\ \lval(\Gamma_m)=\frac7{12}+\frac\kappa6$ and $\uval(\Gamma_m)=\frac23$.
\end{proposition}
\begin{proof}
By \eqref{eq:inf}, $\sup_\sigma\E_{\sigma,\tau_\infty}u\le\frac34\cdot\frac23+\frac12\cdot\frac13=\frac23$, so $\uval\le\frac23$. For the lower value put $p=\frac12+\kappa\le1$. Player~1 plays $t_j=C$ and announces honestly, with two exceptions. If $n_0=1$, he plays $t_1=A$ with probability $p$. If $n_0=0$, then in the first round $\beta$ with $b_\beta=B$ he announces the honest string plus a random $d$ that is uniform on $F^*$ and independent of everything else. This announcement is valid if and only if $d=r_{\beta-1}$, which has probability $\kappa$ whatever player~2 does, and then $c=1$. Let $\tau$ be any strategy of player~2. If $b_1=B$, the conditional expected payoff is $\frac23+\frac\kappa3$, which is larger than $\frac7{12}+\frac\kappa6$. Given $b_1=C$, $t_1=C$ and $n_0$, the play up to player~1's move in round $\beta$ has the same law as under $\sigma_*$ given $b_1=C$ and $n_0$, since the choice of $t_1$ uses an independent randomization. So, by Lemma~\ref{lem:zk}, the probability $q'$ that player~2 plays $B$ later, given $b_1=C$ and $t_1=C$, is the same for $n_0=0$ and $n_0=1$. Hence, given $b_1=C$, the conditional expected payoff is
\[
\tfrac23\Bigl[\tfrac34p+(1-p)\tfrac{1+q'}2\Bigr]+\tfrac13\Bigl[\tfrac{1-q'}2+\kappa q'\Bigr]
=\tfrac12+\tfrac p6+q'\Bigl[\tfrac{1-p}3-\tfrac16+\tfrac\kappa3\Bigr]=\tfrac7{12}+\tfrac\kappa6 .
\]
So $\lval\ge\frac7{12}+\frac\kappa6$. The other two inequalities are Theorem~\ref{th:main}.
\end{proof}

\begin{corollary}[Three payoff values]\label{cor:three}
For every $m\ge2$ there is a game with finite action sets that depend only on which player moves, a finite signal set, perfect recall, SEPM and a Borel payoff on the action histories with values in $\{0,\frac12,1\}$ whose lower and upper values are those of $\Gamma_m$, that is, $\frac7{12}+\frac\kappa6$ and $\frac23$.
\end{corollary}
\begin{proof}
Add to player~2's action of round $j$ a bit $g'_j$, which is told to player~1 together with $w'_j$, before stage $2j+5$, and to player~1's action of round $j$ a bit $g_j$, which is told to player~2 at once like all his actions. In \eqref{eq:u} replace the payoff $\frac34c$, which occurs if round $T$ is a valid stop with $b_T=C$, $t_T=A$, by $c$ if $g_T=g'_T$ and by $\frac12c$ otherwise. The payoff now takes the values $0,\frac12,1$. All actions are still told to both players after at most five stages, so Lemma~\ref{lem:sepm} holds with the same proof. When player~1 chooses $g_T$ he has not been told $g'_T$, and when player~2 chose $g'_T$ the bit $g_T$ had not been chosen. So if one of the players draws his or her bits fairly and independently of everything else, then after such a stop the conditional expectation of the payoff is $\frac34c$, whatever the other player does. In the first part of the proof of Theorem~\ref{th:main} let $\sigma_K$ and $\sigma_*$ draw the bits $g_j$ in this way, in the second part let $\tau_N$ and $\tau_\infty$ draw the bits $g'_j$ in this way. The bits $g_j$ are then independent of $n_0$ and of the bits $e_j$, so the proof of Lemma~\ref{lem:zk} still applies. In the proof of Lemma~\ref{lem:lie} include in $Z$ all the bits $g'_i$, which are independent of the vectors chosen by player~2. In \eqref{eq:inf} and in the estimate for $\tau_N$ the number $\frac34s_1$ is now the expectation of the payoff on $S_1$, respectively on its part before round $N$, because the bit $g'_T$ is fair and independent of everything else that happened up to and including player~1's move in round $T$: until then no signal of player~1 depends on it. Nothing else changes, and the bounds of Theorem~\ref{th:main} follow. Conversely, \eqref{eq:inf} holds for $\tau_\infty$ with fair bits $g'_j$, so $\uval\le\frac23$. If player~1 uses the strategy of the proof of Proposition~\ref{prop:sharp} and draws the bits $g_j$ fairly, then the stop $t_1=A$ after $b_1=C$ again pays $\frac34$ in expectation when $n_0=1$, and the computation there is unchanged; so $\lval\ge\frac7{12}+\frac\kappa6$. The sets are padded as in Section~\ref{sec:game}, with the new bits included.
\end{proof}
Theorem~\ref{th:intro} follows.

\section{Consistency with known theorems}\label{sec:disc}
\paragraph{Winning sets.} Under SEPM the game with winning set $\{u\ge s\}$ has a value for every $s$, by the theorem of Arieli and Levy. We verify this directly for the authenticated-bit example. Let $\sigma^\circ$ be the strategy: play $t_1=A$; announce honestly in round~1 if $n_0=1$, and the honest string plus a uniform $d\in F^*$ if $n_0=0$. Whatever player~2 does, round~1 is then a valid stop with $c=1$ with probability $\frac23+\frac\kappa3$. Let $\tau^\circ$ be the strategy $\tau_1$ of the proof of Theorem~\ref{th:main}: all vectors uniform, $b_1=B$, and $b_j=C$ for $j\ge2$. By Lemma~\ref{lem:lie}, player~1 cannot reach a valid stop with $c=1$ with a larger probability against $\tau^\circ$. This gives the following values for $\Gamma_m$.
\begin{center}\begin{tabular}{llll}\toprule
threshold & value of $\{u\ge s\}$ & optimal for player 1 & optimal for player 2\\\midrule
$0<s\le\frac34$ & $\frac23+\frac\kappa3$ & $\sigma^\circ$ & $\tau^\circ$\\
$\frac34<s\le1$ & $0$ & any & $b_j=C$ for all $j$\\\bottomrule
\end{tabular}\end{center}
For the three-valued game the value of $\{u\ge s\}$ is $\frac23+\frac\kappa3$ if $0<s\le\frac12$ and $\frac13+\frac\kappa6$ if $\frac12<s\le1$, with the optimal strategies $\sigma^\circ$ (with fair $g_j$) and $\tau^\circ$, respectively $\tau_\infty$ (with fair $g'_j$). There is no contradiction, and the thresholds show where the difficulty lies. Let $q$ be the probability that player~2 ever plays $B$ against the strategy $\sigma_*$ of Lemma~\ref{lem:zk} in $\Gamma_m$. If she plays optimally for a threshold $s\le\frac12$, then $q=1$, since player~1 can otherwise win with probability $\frac23+\frac13(1-q+\kappa q)$: he follows $\sigma_*$, but if $n_0=0$ he adds a uniform $d\in F^*$ to his announcement in the first round with $b_j=B$. If she plays optimally for a threshold $s>\frac34$, then $q=0$, since $\sigma_*$ wins with probability $\frac23q$. No strategy does both.

\paragraph{Where the proof of Arieli and Levy stops.} They compare both values of the game with the value of an auxiliary stochastic game of perfect information, and there they replace a Borel winning set by a compact subset of almost the same value and, symmetrically, by an open superset of almost the same value. Games with compact winning sets have a value under any monitoring with perfect recall (their Proposition~3.6). For a payoff function $u$ the analogue would be, for every $\epsilon>0$, an upper semicontinuous function $g\le u$ and a lower semicontinuous function $g'\ge u$ whose games have values that differ by at most $\epsilon$. Such games do have values in $\Gamma_m$: for fixed $\tau$ the expectation of an upper semicontinuous payoff is an upper semicontinuous function of player~1's pure strategy, the set of these strategies is compact, and the minimax theorem of \citet{fan} gives a value in mixed strategies, which are equivalent to behavioral strategies by Kuhn's theorem; for $g'$ exchange the players. But the value for $g$ is at most $\lval$ and the value for $g'$ is at least $\uval$. So in $\Gamma_m$ they always differ by at least $\frac1{12}-\frac\kappa6$, and no such pair exists for small $\epsilon$. For indicator functions such pairs exist under SEPM, by the proof of Arieli and Levy.

\paragraph{Why the payoff $\frac12$ is not replaced by a lottery.} In Corollary~\ref{cor:three} the payoff $\frac34$ is replaced by a fair matching of bits. The payoff $\frac12$ on $\{T=\infty\}$ cannot be treated in this way, in accordance with the theorem for winning sets. The outcome of the lottery would have to be a function of the actions, player~2 would learn it while play goes on, with an error as small as she likes, and she could then stop if and only if it is unfavourable to her.

\paragraph{The hidden bits.} If the bits $n_j$ were declared to be states of Nature, SEPM would fail. Indeed, let player~1 always announce honestly and let nobody stop. The beliefs ``$n_0=0$'' and ``$n_0=1$'' are admissible, since both events have positive probability. They give mutually singular laws of the play of states and actions but the same law of player~2's signals, by the proof of Lemma~\ref{lem:zk}. If the bits $n_j$ were disclosed to player~2, after any fixed delay, the game would have a value; see Section~\ref{bd:back}.

\paragraph{Deterministic signals.} If all signals are functions of the past actions, eventual perfect monitoring implies that every bounded Borel payoff has a value \citep{atashbar}; this is also a case of Proposition~\ref{bd:states}. The game $\Gamma_m$ is not of this kind. Its signals contain the random bits $n_j$, which are not functions of the actions and are never told to player~2. In the deterministic case each player eventually knows the past signals of the opponent, because they are functions of the play; in $\Gamma_m$ player~2 knows the play but not the signals of player~1. Section~\ref{bd:back} shows at which step the proof uses this.

\section{Where the boundary lies: disclosed noise restores the value}\label{bd:sec}
In the game $\Gamma_m$ both players learn every action, and what stays private for ever is the noise in player~1's signals. This section shows that, for finite or countable signal sets, a game with SEPM can fail to have a value only if signals of arbitrarily late stages stay undisclosed (Corollary~\ref{bd:renew}). The converse is not claimed: undisclosed noise alone does not exclude a value. If each player eventually learns, besides the play, the past signals of the opponent, then every bounded Borel payoff has a value (Theorem~\ref{bd:learn}). It is even enough that this holds for the signals of all but finitely many stages (Theorem~\ref{bd:finite}). A second and independent sufficient condition is that from time to time the whole past play is known to both players at once (Theorem~\ref{bd:cuts}); then the noise may stay private. The outside results used are Borel determinacy for games with perfect information \citep{martin1975}, the minimax theorem, Kuhn's theorem, the Schauder--Tychonoff fixed point theorem, martingale convergence, Dini's theorem and elementary facts on entropy.

\subsection{Games with moves of Nature and information maps}\label{bd:model}
It is convenient to treat Nature's draws of states and signals alike. Let $C_n$ and $A_n$ be finite nonempty sets. At stage $n$ Nature draws $c_n\in C_n$ from a law $q_n(\cdot\mid g_{n-1})$, where $g_{n-1}=(c_1,a_1,\dots,c_{n-1},a_{n-1})$; then player~1 (if $n$ is odd) or player~2 (if $n$ is even) chooses $a_n\in A_n$. Put $g_n^-=(g_{n-1},c_n)$. Before the choice each player $i$ is told $\lambda^i_n=\lambda^i_n(g^-_n)$, where $\lambda^i_n$ is a map into a finite set. A history or play is \emph{possible} if $q_k(c_k\mid g_{k-1})>0$ for all its stages $k$. All histories and plays below are possible ones, and ``$\lambda^i_n$ determines $f$'' means that $f$ is a function of $\lambda^i_n$ on the set of possible histories. The set $\Omega$ of possible plays $\omega=(c_1,a_1,c_2,a_2,\dots)$ is closed in a product of finite sets, hence compact. We assume \emph{perfect recall}: $\lambda^i_n$ determines $\lambda^i_{n-1}$, and it determines $a_{n-1}$ if player~$i$ moves at stage $n-1$.

A strategy $x$ of player~1 consists of maps $x_n$, $n$ odd, from the finite set of values of $\lambda^1_n$ to $\Delta(A_n)$; similarly $y=(y_n)_{n\text{ even}}$ for player~2. The sets $\mathcal X,\mathcal Y$ of strategies are countable products of simplices, compact, convex and metrizable. The law $\Prb_{x,y}$ on $\Omega$ is given by
\begin{equation}\label{bd:law}
 \Prb_{x,y}(g_n)=\prod_{k\le n}q_k(c_k\mid g_{k-1})\prod_{k\le n,\ k\text{ odd}}x_k(\lambda^1_k)(a_k)\prod_{k\le n,\ k\text{ even}}y_k(\lambda^2_k)(a_k).
\end{equation}
Payoffs are Borel functions $u:\Omega\to[0,1]$, and $\lval,\uval$ are defined as before. Two standard facts will be used.
\begin{itemize}[nosep]
\item[(K)] (Kuhn) If player~1 uses private randomization and memory, in particular if he draws a strategy at random at the start, there is $x\in\mathcal X$ that induces the same law on $\Omega$ against every strategy of the opponent. This follows from \eqref{bd:law}, since the second product is the only one that changes and its factors are functions of what player~1 remembers. Conversely, every $x\in\mathcal X$ induces the same laws as a random pure strategy, obtained by drawing the actions $x_n(\ell)$ independently for all $n$ and $\ell$ at the start.
\item[(T)] If $\|y_n(\ell)-y'_n(\ell)\|\le\delta_n$ for all $n$ and $\ell$, where $\|\mu-\nu\|=\sup_B|\mu(B)-\nu(B)|$, then $|\E_{x,y}u-\E_{x,y'}u|\le\sum_n\delta_n$ for all $x$: couple the two plays stage by stage until they separate.
\end{itemize}
Both hold for either player.

The games of \citet[Definition~2.10]{arieli} with finite signal sets are of this form, with $c_n=(z_n,\theta^1_n,\theta^2_n)$ and $\lambda^i_n$ consisting of player~$i$'s signals $\theta^i_1,\dots,\theta^i_n$ and his own actions before $n$. (By Assumption~2.2 there the former determine the latter, so that this does not enlarge the set of strategies.) For such a game we call $\omega$ the \emph{enlarged play}; it contains the states, the actions and all signals of both players. The payoffs of Arieli and Levy depend on the states and actions only. Theorem~\ref{bd:learn} allows them to depend on the signals too.

\subsection{Martin's reduction}
\begin{lemma}\label{bd:martin}
Let a tree be given in which every node $h$ has finitely many, and at least one, successors $hs$. For every node let $A(h),B(h)$ be finite nonempty sets, and for $(\alpha,\beta)\in A(h)\times B(h)$ let $p_h(\cdot\mid\alpha,\beta)$ be a law on the successors. Let $F$ be a Borel function from the infinite branches to $[0,1]$. There is $v\in[0,1]$ such that for every $\epsilon>0$ there are $x^*=(x^*(h))_h\in\prod_h\Delta(A(h))$ and $y^*\in\prod_h\Delta(B(h))$ with the following properties. Let $H=(h_0,h_1,\dots)$ be a random branch from the root, adapted to a filtration $(\mathcal F_i)$.
\begin{enumerate}[label=(\alph*),nosep]
\item If there are $\mathcal F_i$-measurable $\nu_i\in\Delta(B(h_i))$ with\[\Prb(h_{i+1}=h_is\mid\mathcal F_i)=\sum_{\alpha,\beta}x^*(h_i)(\alpha)\nu_i(\beta)p_{h_i}(s\mid\alpha,\beta)\] for all $i,s$, then $\E F(H)\ge v-\epsilon$.
\item If there are $\mathcal F_i$-measurable $\mu_i\in\Delta(A(h_i))$ with\[\Prb(h_{i+1}=h_is\mid\mathcal F_i)=\sum_{\alpha,\beta}\mu_i(\alpha)y^*(h_i)(\beta)p_{h_i}(s\mid\alpha,\beta)\] for all $i,s$, then $\E F(H)\le v+\epsilon$.
\end{enumerate}
If at every node $A(h)$ or $B(h)$ is a singleton, all $x^*(h)$ and $y^*(h)$ can be chosen to be point masses.
\end{lemma}
\begin{proof}
The argument is that of \citet{martin1998}. For a vector $a=(a_s)$ of reals indexed by the successors of $h$ let $V_h(a)$ be the value of the finite matrix game with entries $\sum_sp_h(s\mid\alpha,\beta)a_s$. The function $V_h$ is monotone and continuous, and $V_h(a)=d$ if all $a_s=d$. For rational $r\in(0,1)$ consider the following game $M(r)$ of perfect information. The initial position is the root with label $d_0=r$. At a node $h$ with label $d>0$ \emph{Proposer} names a rational vector $a\in[0,1]^{\{s\}}$ with $V_h(a)\ge d$, and \emph{Challenger} answers with a successor $s$ with $a_s>0$, which exists since otherwise $V_h(a)=0$. The new node is $hs$, with label $a_s$. Proposer wins the run if $\limsup_id_i\le F$ on the branch obtained. This is a Borel game with countably many moves at each position, so it is determined \citep{martin1975}.

\emph{If Proposer has a winning strategy in $M(r)$, then (a) holds with $v-\epsilon$ replaced by $r$ for some $x^*$.} Follow this strategy along the nodes of the tree; the position is a function of the node $h$. Let $x^*(h)$ be optimal in the matrix game of the vector $a$ that is proposed at $h$. If a successor with $a_s=0$ occurs, the label is defined to be $0$ from then on and $x^*$ is arbitrary there. Under the assumption of (a) the conditional expectation of the next label is at least $V_h(a)\ge d_i$. So the labels form a bounded submartingale; they converge a.s., and the limit has expectation at least $r$. The limit is at most $F(H)$, because Proposer wins, or because it is $0$.

\emph{If Challenger has a winning strategy in $M(r)$, then (b) holds with $v+\epsilon$ replaced by $r+\epsilon$ for some $y^*$.} Let $\epsilon_i>0$, $\sum\epsilon_i\le\epsilon$. Consider a position with node $h$ at depth $i$ and label $d$, consistent with the winning strategy. Let $b_s$ be the infimum of $a_s$ over the legal proposals $a$ that are answered by $s$, $b_s=\infty$ if there are none, and $\bar b_s=\min(1,b_s)$. We claim that $V_h(\bar b)\le d$. Otherwise put $a_s=0$ if $b_s=0$, $a_s=1$ if $b_s=\infty$, and let $a_s\in[0,b_s)$ be rational and close to $\bar b_s$ if $0<b_s<\infty$ (then $b_s\le1$). By continuity $V_h(a)>d$ if these numbers are close enough. So $a$ is legal and is answered by some $s$ with $a_s>0$. Then $b_s\neq0$, $b_s\ne\infty$ and $a_s<b_s$, which contradicts the definition of $b_s$. Now let $y^*(h)$ be optimal for player~2 in the matrix game of $\bar b$. For every $s$ with $b_s<\infty$ fix a legal proposal that is answered by $s$ with $a_s\le b_s+\epsilon_i$; it leads to the next position if $hs$ occurs. If $b_s=\infty$ and $hs$ occurs, the label is $1$ from then on, and $y^*$ is arbitrary there. The position is again a function of the node. Under the assumption of (b) the conditional expectation of the next label is at most $V_h(\bar b)+\epsilon_i\le d_i+\epsilon_i$. So the labels converge a.s.\ to a limit of expectation at most $r+\epsilon$, and the limit is at least $F(H)$, because Challenger wins, or because it is $1$.

Let $v$ be the supremum of the rational $r\in(0,1)$ for which Proposer wins $M(r)$, and $v=0$ if there are none. For $r>v$ Challenger wins. This gives (a) and (b); if $v=0$ in (a) or $v=1$ in (b), nothing has to be shown. If one of the two sets is a singleton, optimal strategies in the matrix games can be chosen pure.
\end{proof}

\subsection{Continuous responses}
Here is the main step. It needs disclosure in one direction only. Let $w_n=w_n(g_n)$ be maps into finite sets and suppose that $u$ is a Borel function of the sequence $(w_1,w_2,\dots)$; we then write $u$ also for this function of the sequence. Consider the following conditions, for a strictly increasing sequence of integers $D_m>m$, $m\ge1$:
\begin{itemize}[nosep]
\item[(R1)] if $t$ is even and $t\ge D_m$, then $\lambda^2_t$ determines $\lambda^1_m$;
\item[(R2)] if $n\ge D_m$, then $\lambda^1_n$ determines $w_1,\dots,w_m$.
\end{itemize}
\begin{proposition}\label{bd:resp}
Under (R1) and (R2) there is for every $\epsilon>0$ a continuous map $S:\mathcal Y\to\mathcal X$ with $\E_{S(y),y}u\ge\uval-3\epsilon$ for all $y\in\mathcal Y$.
\end{proposition}
\begin{proof}
Let $\rho(t)=\max(\{0\}\cup\{m:D_m\le t\})$. Then $\rho(t)<t$, and $\rho$ is nondecreasing and unbounded. We may assume $\epsilon<1$. Choose $\delta_n>0$ with $\sum\delta_n\le\epsilon$, and for even $n$ a finite set $Q_n$ of strictly positive laws on $A_n$ such that every law on $A_n$ is at distance less than $\delta_n$ from an element of $Q_n$. Let $\mathcal Q\subset\mathcal Y$ be the set of strategies with all values $y_n(\ell)$ in $Q_n$.

\emph{Step 1: the auxiliary tree.} We define a tree with moves of player~1, player~2 and chance, all of them public. First there is group $0$, in which player~2 \emph{declares} the maps $y_t$, with values in $Q_t$, for all even $t$ with $\rho(t)=0$. For $s=1,2,\dots$ group $s$ consists of the following moves.
\begin{enumerate}[label=(\roman*),nosep]
\item Chance announces a value of $\lambda^1_s$.
\item Player~2 declares the maps $y_t$, with values in $Q_t$, for the finitely many even $t$ with $\rho(t)=s$.
\item If $s$ is odd, player~1 chooses $a_s\in A_s$.
\end{enumerate}
To define the law in (i), let $\tau$ be the node before group $s$. Let $C(\tau)$ be the set of the possible histories $g_{s-1}$ whose values $\lambda^1_k$, $k<s$, and $a_k$, $k<s$ odd, are those recorded in $\tau$. For $g_{s-1}\in C(\tau)$ let
\[
 W_\tau(g_{s-1})=\prod_{k<s}q_k(c_k\mid g_{k-1})\prod_{k<s,\ k\text{ even}}y_k(\lambda^2_k)(a_k)>0 .
\]
All maps $y_k$ that occur here have been declared, since $\rho(k)<k<s$. Chance draws $g_{s-1}\in C(\tau)$ with probability proportional to $W_\tau$, then $c_s$ from $q_s(\cdot\mid g_{s-1})$, and announces $\lambda^1_s(g_{s-1},c_s)$ and nothing else. The successors in the tree are the values of positive probability. By induction $C(\tau)\ne\emptyset$ for every node $\tau$. Let $W(\tau)=\sum_{C(\tau)}W_\tau$. If $\tau'$ is a node before group $s+1$ that extends $\tau$, then $C(\tau')$ consists of the $(g_{s-1},c_s,a_s)$ with $g_{s-1}\in C(\tau)$ that give the announced value and, if $s$ is odd, the recorded $a_s$. For even $s$ the factors $y_s(\lambda^2_s)(a_s)$ add up to $1$ over $a_s$. Hence
\begin{equation}\label{bd:W}
 \frac{W(\tau')}{W(\tau)}=\text{the probability of the announcement of group $s$ in $\tau'$, given $\tau$.}
\end{equation}

\emph{The payoff.} Along an infinite branch $\zeta$ of the tree with nodes $\tau_s$ before group $s$, the sets $C(\tau_s)$ are finite and nonempty, and the elements of $C(\tau_{s+1})$ extend elements of $C(\tau_s)$. By compactness there is a possible play all of whose histories $g_{s-1}$ belong to $C(\tau_s)$. By (R2) all such plays have the same sequence $(w_1,w_2,\dots)$, and $w_m$ is determined by the first $D_m$ groups of $\zeta$. Denote this sequence by $\pi(\zeta)$. The map $\pi$ is continuous, so $u\circ\pi$ is a Borel function of the branch, and we take it as the payoff.

\emph{Step 2: transfer of strategies.} Let $M$ be a pure strategy of player~2 in the tree, i.e.\ a choice of a declaration at each of her nodes. It induces a strategy $y^M\in\mathcal Q$ as follows. At an even stage $t$ let $s=\rho(t)$. By (R1) player~2 knows $\lambda^1_s$, hence by perfect recall all $\lambda^1_k$, $k\le s$, and $a_k$, $k<s$ odd. So she can replay $M$: she computes the declaration of group $0$, then that of group $1$ from $\lambda^1_1$, that of group $2$ from $\lambda^1_1,a_1,\lambda^1_2$, and so on, up to the declaration of group $s$. (The values used come from the actual history. This history belongs to the sets $C(\cdot)$ of the nodes in question, so these nodes are in the tree.) The last declaration contains a map $y_t$, and she plays $y_t(\lambda^2_t)$.

Let $X$ be a pure strategy of player~1 in the tree. Together with $M$ it induces a pure strategy $x^{M,X}$ in the original game: at an odd stage $n$ player~1 knows $\lambda^1_k$, $k\le n$, and his actions, he computes the declarations of $M$ up to group $n$, and he plays the action that $X$ prescribes at the node so obtained.

\emph{Claim.} The law of $(w_1,w_2,\dots)$ under $(x^{M,X},y^M)$ is the law of $\pi(\zeta)$ under $(X,M)$. For a play $\omega$ let $Z(\omega)$ be the branch formed by the values $\lambda^1_s$ and the actions $a_s$, $s$ odd, along $\omega$ and the declarations of $M$. Let $Z_{<s}$ be its node before group $s$; it is a function of $g_{s-1}$. By \eqref{bd:law}, $\Prb_{x^{M,X},y^M}(g_{s-1})=W_\tau(g_{s-1})$ if $\tau=Z_{<s}(g_{s-1})$ is consistent with $X$, and it is $0$ otherwise, because by the definition of $y^M$ the law used at the even stages $k<s$ is given by the map $y_k$ declared in $\tau$. For $\tau$ consistent with $M$ we have $C(\tau)=\{g_{s-1}:Z_{<s}(g_{s-1})=\tau\}$. So a node $\tau$ consistent with $M$ and $X$ has probability $W(\tau)$ under $Z$, and by \eqref{bd:W} this is its probability in the tree. Hence $Z(\omega)$ has the law of $\zeta$. The play $\omega$ is one of the plays that define $\pi(Z(\omega))$, so $\pi(Z(\omega))$ is the sequence $(w_n)$ of $\omega$. This proves the claim.

\emph{Step 3: values.} Let $v$ be the number given by Lemma~\ref{bd:martin} for the tree and $u\circ\pi$; at each node at most one player has a choice, so the strategies there are pure. We show $v\ge\uval$. Let $M$ guarantee $v+\eta$ to player~2. A pure strategy $x$ of the original game defines a strategy $X$ in the tree that ignores the declarations, and $x^{M,X}=x$. So $\E_{x,y^M}u\le v+\eta$ for every pure $x$, and by integration for every $x\in\mathcal X$. Hence $\uval\le v+\eta$ for all $\eta>0$.

Now let $X$ be a pure strategy of player~1 in the tree that guarantees $v-\epsilon$. For $y\in\mathcal Q$ let $M_y$ be the strategy that declares the maps of $y$ on schedule; then $y^{M_y}=y$. Put $X(y)=x^{M_y,X}$. We obtain
\begin{equation}\label{bd:grid}
 \E_{X(y),y}u\ge\uval-\epsilon\qquad(y\in\mathcal Q),
\end{equation}
and the action $X(y)_n(\ell)$ depends only on the maps $y_t$ with $\rho(t)\le n$, that is, on finitely many coordinates of $y$.

\emph{Step 4: rounding.} For $y\in\mathcal Y$ let $\mu_y$ be the law of a random $y'\in\mathcal Q$ with independent coordinates, where $y'_n(\ell)=r\in Q_n$ has probability proportional to $(\delta_n-\|r-y_n(\ell)\|)^+$. The sum of these numbers is positive by the choice of $Q_n$, so the probabilities are continuous in $y$. Let player~1 draw $y'$ from $\mu_y$ and play the pure strategy $X(y')$ with probability $1-\epsilon$, and with probability $\epsilon$ a uniformly drawn pure strategy. By (T) and \eqref{bd:grid} the expected payoff against $y$ is at least $(1-\epsilon)(\uval-2\epsilon)\ge\uval-3\epsilon$. Let $S(y)$ be the equivalent strategy of (K): $S(y)_n(\ell)(a)$ is the conditional probability that the drawn pure strategy prescribes $a$ at $\ell$, given that it prescribes the earlier own actions recorded in $\ell$ at the earlier information recorded in $\ell$. The condition has positive probability because of the uniform part. Numerator and denominator depend on finitely many coordinates of $X(y')$, hence of $y'$; so they are finite sums of products of the continuous functions above, and $S$ is continuous.
\end{proof}

\subsection{Disclosure with deadlines}
\begin{theorem}\label{bd:dead}
Suppose that for every $m$ there is a stage $D_m>m$ such that for $n\ge D_m$ each of $\lambda^1_n$ and $\lambda^2_n$ determines $g_m$. Then $\lval=\uval$ for every Borel $u:\Omega\to[0,1]$.
\end{theorem}
\begin{proof}
We may take the $D_m$ strictly increasing. Conditions (R1) and (R2) hold with $w_n=(c_n,a_n)$, since $g_m$ determines $g_m^-$ and thus $\lambda^1_m$. They also hold with the players, and the words ``odd'' and ``even'', exchanged. The proof of Proposition~\ref{bd:resp} does not use which player moves at odd stages: it only uses that $\rho(t)<t$ and that in group $s$ the announcement and the declarations precede the choice of $a_s$. So for $\epsilon>0$ there are continuous maps $S:\mathcal Y\to\mathcal X$ and, using the payoff $1-u$, $R:\mathcal X\to\mathcal Y$ with
\[
 \E_{S(y),y}u\ge\uval-3\epsilon,\qquad\E_{x,R(x)}u\le\lval+3\epsilon\qquad\text{for all }x,y .
\]
The continuous map $(x,y)\mapsto(S(y),R(x))$ of the compact convex set $\mathcal X\times\mathcal Y$ into itself has a fixed point, by the Schauder--Tychonoff theorem. At a fixed point $(\hat x,\hat y)$ we have $\uval-3\epsilon\le\E_{\hat x,\hat y}u\le\lval+3\epsilon$. Let $\epsilon\to0$.
\end{proof}
For games without moves of Nature, in which the players move in turn, this is the theorem of \citet{atashbar}, whose first proof we have followed; there the hypothesis is that each player's information eventually distinguishes any two different plays, which by compactness gives deadlines $D_m$. The declared mixtures go back to \citet{shmaya}. Here Nature is an additional opponent whose tables are fixed and known. That her draws are private and influence later draws does not matter, because the weights $W_\tau$ include them and because the players learn them.

\subsection{Learning instead of deadlines}
In general no deadlines exist. We now compare a game with one in which certain facts are announced.

Let $1<N_1<N_2<\cdots$ be stages and let $f_m$ be a function of $g_{N_m-1}$ with finitely many values. Let $\Gamma^f$ be the game that differs from $\Gamma$ only in that $f_m$ is told to both players before the move of stage $N_m$, for every $m$. (So $\lambda^i_n$ is replaced by $\lambda^i_n$ together with $(f_m)_{N_m\le n}$.) We say that $f_m$ \emph{can be estimated at $N_m$ with error $\delta$} if for each player $i$ and each of his strategies in $\Gamma$ there is a map $\varphi$ such that $\varphi(\lambda^i_{N_m})\ne f_m$ has probability at most $\delta$, whatever strategy the opponent uses. As this probability depends on the strategies at the stages before $N_m$ only, so may $\varphi$.

\begin{lemma}[Comparison]\label{bd:comp}
If $f_m$ can be estimated at $N_m$ with error $\delta_m$, for all $m$, then
\[
 \lval(\Gamma)\ge\lval(\Gamma^f)-\sum_m\delta_m\qquad\text{and}\qquad\uval(\Gamma)\le\uval(\Gamma^f)+\sum_m\delta_m .
\]
\end{lemma}
\begin{proof}
Let $x'$ be a strategy of player~1 in $\Gamma^f$. Define $x$ in $\Gamma$ recursively. At a stage $n<N_1$ let $x_n=x'_n$. If $x_n$ is defined for $n<N_m$, let $\varphi_m$ be an estimator of $f_m$ for this strategy, and at the stages $N_m\le n<N_{m+1}$ play $x'_n$ with $f_j$ replaced by $\varphi_j(\lambda^1_{N_j})$, $j\le m$; play arbitrarily if this is not a possible value of the information in $\Gamma^f$. Let $y$ be a strategy of player~2 in $\Gamma$, and use it in $\Gamma^f$ too, where she ignores the announcements. Let $B_n$ be the event that $\varphi_j(\lambda^1_{N_j})\ne f_j$ for some $j$ with $N_j\le n$, and $B=\bigcup B_n$. By \eqref{bd:law} histories $g_n$ outside $B_n$ have the same probability under $(x,y)$ in $\Gamma$ and under $(x',y)$ in $\Gamma^f$. So the two laws on $\Omega$ agree on $E\setminus B_n$ for every event $E$ that depends on $g_n$, hence on $E\setminus B$ for all cylinders $E$ (let $n\to\infty$), hence for all Borel sets $E$. In particular $B$ has the same probability under both, which is at most $\sum\delta_m$. Thus $\E_{x,y}u\ge\E^f_{x',y}u-\sum\delta_m\ge\inf_{y'}\E^f_{x',y'}u-\sum\delta_m$. This proves the first inequality; the second is symmetric.
\end{proof}

We say that a function $f$ on $\Omega$ with values in a standard Borel space is \emph{eventually learned} if for every profile $(x,y)$ and $i=1,2$ there is a Borel function $\psi$ with $f=\psi(\lambda^i_1,\lambda^i_2,\dots)$ $\Prb_{x,y}$-almost surely.

\begin{lemma}[Uniform learning]\label{bd:unif}
Let $f$ be a function of $g_m$ with finitely many values. If $f$ is eventually learned, then for every $\delta>0$ there is $N_0>m$ such that for every $N\ge N_0$ the function $f$ can be estimated at $N$ with error $\delta$.
\end{lemma}
\begin{proof}
Let $i=1$. For $N>m$ and a profile $(x,y)$ let $r_N(x,y)$ be the minimum of $\Prb_{x,y}(\varphi(\lambda^1_N)\ne f)$ over the finitely many maps $\varphi$ from the values of $\lambda^1_N$ to those of $f$. By \eqref{bd:law}, $r_N$ is a continuous function on $\mathcal X\times\mathcal Y$. By perfect recall $r_{N+1}\le r_N$. Moreover
\[
 r_N(x,y)=\E_{x,y}\bigl[1-\max_e\Prb_{x,y}(f=e\mid\lambda^1_N)\bigr]\longrightarrow0\qquad(N\to\infty),
\]
because $\Prb_{x,y}(f=e\mid\lambda^1_N)\to\Prb_{x,y}(f=e\mid\lambda^1_1,\lambda^1_2,\dots)=\one_{\{f=e\}}$ a.s.\ by martingale convergence and the hypothesis. By Dini's theorem the convergence is uniform on the compact space $\mathcal X\times\mathcal Y$. Take $N_0$ such that $r_N\le\delta/2$ for $N\ge N_0$.

Fix $N\ge N_0$ and $x$. Consider the finite zero-sum game in which a statistician chooses $\varphi$, player~2 chooses a pure strategy for the stages before $N$, and the statistician pays $\Prb_{x,y}(\varphi(\lambda^1_N)\ne f)$. By (K) a mixed strategy of player~2 is equivalent to some $y\in\mathcal Y$, so against every mixed strategy of player~2 the statistician has a $\varphi$ with a payment of at most $\delta/2$. By the minimax theorem there is a probability $\mu$ on the maps $\varphi$ such that the $\mu$-average payment is at most $\delta/2$ for every $y$. Let $\bar\varphi(\ell)$ be a value $e$ with maximal $\mu\{\varphi(\ell)=e\}$. If $\bar\varphi(\ell)\ne e$ then $\mu\{\varphi(\ell)\ne e\}\ge\frac12$. Hence $\Prb_{x,y}(\bar\varphi(\lambda^1_N)\ne f)\le2\cdot\delta/2$ for all $y$. The case $i=2$ is symmetric, and one takes the larger $N_0$.
\end{proof}

\begin{theorem}\label{bd:learn}
If the play $\omega\in\Omega$ is eventually learned, then $\lval=\uval$ for every Borel $u:\Omega\to[0,1]$. In particular this holds if any two different possible plays $\omega\ne\omega'$ are distinguished by $\lambda^i_n$ for some $n$, for $i=1$ and for $i=2$.
\end{theorem}
\begin{proof}
Let $\epsilon>0$. Each $g_m$ is eventually learned. By Lemma~\ref{bd:unif} there are $N_1<N_2<\cdots$ with $N_m>m$ such that $g_m$ can be estimated at $N_m$ with error $\epsilon2^{-m}$. In the game $\Gamma^f$ with $f_m=g_m$ the information of each player determines $g_m$ from stage $N_m$ on. So $\Gamma^f$ has a value by Theorem~\ref{bd:dead}, and Lemma~\ref{bd:comp} gives $\uval(\Gamma)-\lval(\Gamma)\le2\epsilon$.

In the last statement the map $\omega\mapsto(\lambda^i_n)_n$ is continuous and injective on the compact space $\Omega$. So it has a continuous inverse on its image, and $\omega$ is a Borel function of $(\lambda^i_n)_n$. (In this case compactness even gives deadlines $D_m$, and Theorem~\ref{bd:dead} applies directly.)
\end{proof}
The hypothesis concerns possible plays only, and the statement of Lemma~\ref{bd:comp} shows that disclosure need not be exact at any finite time: errors whose probabilities can be made summable with arbitrarily small sum are harmless. No beliefs on Nature are needed.

For a game of Definition~2.10 of \citet{arieli} the hypothesis of Theorem~\ref{bd:learn} says that each player eventually learns the states, the actions \emph{and the signals of the opponent}. The next proposition says what happens if the noise is counted among the states: if SEPM still holds for the game written in this way, then the value exists. For $\Gamma_m$ it does not hold; see the paragraph on the hidden bits in Section~\ref{sec:disc}.
\begin{proposition}\label{bd:states}
Let $\Gamma$ be a game of Definition~2.10 of \citet{arieli} with finite signal sets, and let $\Gamma^*$ be the same game written with the states $z^*_n=(z_n,\theta^1_n,\theta^2_n)$, so that each player's signal is a function of the state. (Perfect recall is needed at possible histories only, where $\Gamma^*$ inherits it from $\Gamma$. If one wants it at all histories, one lets the signals in $\Gamma^*$ also repeat the player's own last action, which changes nothing at possible histories.) Then $\Gamma^*$ satisfies SEPM (Definition~2.12 there) if and only if any two different possible enlarged plays give player~$i$ different signal sequences, for $i=1,2$. In this case every bounded Borel function of the enlarged play has a value. In particular a game of Definition~2.10 in which the signals of stage $n$ are functions of the past states and actions and of the current state $z_n$ has a value under SEPM for every bounded Borel payoff.
\end{proposition}
\begin{proof}
Write $\theta^i(\omega)$ for player~$i$'s signal sequence. Suppose first that $\theta^1,\theta^2$ are injective on $\Omega$. Under any beliefs on Nature the enlarged play lies in $\Omega$ a.s. If $\mu\perp\mu'$ are laws on $\Omega$ and $D\subset\Omega$ is a Borel set with $\mu(D)=1$, $\mu'(D)=0$, then $\theta^i(D)$ is Borel, because $\theta^i$ is a homeomorphism of the compact space $\Omega$ onto its image, and it separates the laws of the signals. So SEPM holds. Conversely let $\omega\ne\omega'$ be possible plays with $\theta^i(\omega)=\theta^i(\omega')$. Since the draws along $\omega$ have positive probability, there is a belief on Nature $\hat q$ under which Nature follows $\omega$ as long as the history does (take $S_{n,h}=\{z^*_n\}$ for the prefixes $h$ of $\omega$ and $S_{n,h}$ the whole set otherwise). Let the players play the actions of $\omega$ at every stage, whatever they are told. Then the play is $\omega$ a.s. The same can be done for $\omega'$. The two Dirac laws on plays are mutually singular, but the laws of player~$i$'s signals coincide, and SEPM fails. The second statement follows from Theorem~\ref{bd:learn}. In the last one, the signals are functions of the play of states and actions, so there are finitely many at each stage. So a possible enlarged play corresponds to a possible play of states and actions, and SEPM for $\Gamma$ gives, by the converse part of the proof applied to $\Gamma$, that $\theta^i$ is injective.
\end{proof}

\subsection{Under SEPM: noise must be renewed for ever}
Now let $\Gamma$ be a game of Definition~2.10 of \citet{arieli} with finite signal sets, and let $h_n=(z_1,a_1,\dots,z_n,a_n)$. There the laws of $z_n$ and of $(\theta^1_n,\theta^2_n)$ depend on the past states and actions only, and $u$ is a function of $h_\infty$. The following is known \citep[Proposition~3.1 and Corollary~3.2]{arieli}; we include the short proof.
\begin{lemma}\label{bd:sepm}
If $\Gamma$ satisfies SEPM, then $h_\infty$ is eventually learned.
\end{lemma}
\begin{proof}
It suffices to consider $h_m$ for fixed $m$. Let $(\sigma,\tau)$ be a profile. For a possible history $\bar h$ of length $m$ let $\Prb_{\bar h}$ be the law of the enlarged play if both players play the actions of $\bar h$ at the stages up to $m$ and follow $(\sigma,\tau)$ afterwards, and if Nature follows the belief that chooses the states of $\bar h$ up to stage $m$ as long as the history agrees with $\bar h$, and is the true one otherwise. In \eqref{bd:law}, for a history extending $\bar h$, the factors for the signals of all stages and all factors of stages after $m$ are the same under $\Prb_{\sigma,\tau}$ and $\Prb_{\bar h}$, while the other factors are $1$ under $\Prb_{\bar h}$. Hence $\Prb_{\sigma,\tau}(E\cap\{h_m=\bar h\})\le\Prb_{\bar h}(E)$ for every event $E$. If $\bar h\ne\bar h'$, the laws of $h_\infty$ under $\Prb_{\bar h}$ and $\Prb_{\bar h'}$ live on disjoint sets, so by SEPM the laws of player~$i$'s signals are mutually singular. There is a Borel set $B(\bar h,\bar h')$ of signal sequences of probability $1$ under $\Prb_{\bar h}$ and $0$ under $\Prb_{\bar h'}$. Let $\psi(\theta^i)$ be the history $\bar h$ such that $\theta^i\in B(\bar h,\bar h')\setminus B(\bar h',\bar h)$ for all $\bar h'\ne\bar h$, if there is one. At most one $\bar h$ has this property, and on $\{h_m=\bar h\}$ the history $\bar h$ has it $\Prb_{\sigma,\tau}$-almost surely.
\end{proof}

\begin{theorem}\label{bd:finite}
Let $\Gamma$ be a game of Definition~2.10 of \citet{arieli} with finite signal sets, so that the laws of $z_n$ and of $(\theta^1_n,\theta^2_n)$ depend on the past states and actions only, and let $n_0\ge0$. Suppose that $h_\infty$ and the signals $\theta^1_n,\theta^2_n$ of all stages $n>n_0$ are eventually learned. Nothing is assumed about the signals of the stages $n\le n_0$; they may be correlated and may stay private for ever. Then $\lval=\uval$ for every Borel $u:H_\infty\to[0,1]$.
\end{theorem}
\begin{proof}
Let $f_n$ consist of $h_n$ and of $\theta^1_k,\theta^2_k$ for $n_0<k\le n$. By Lemmas~\ref{bd:unif} and \ref{bd:comp}, as in the proof of Theorem~\ref{bd:learn}, it is enough to prove the statement for games in which $f_m$ is announced to both players at a stage $N_m>m$, for every $m$, with $N_1<N_2<\cdots$. Let $\Gamma$ now denote such a game. Let $T$ and $R$ be the sequences of the signals of player~1 and of player~2 at the stages up to $n_0$. Let $\max(n_0,1)\le d_0<d_1<\cdots$ with $d_j\ge N_{d_{j-1}}$ for $j\ge1$, and $f^j=f_{d_j}$. Put $d_{-1}=0$. \emph{Block} $j\ge0$ is the set of stages $d_{j-1}<n\le d_j$. The \emph{beginning} of block $j+1$ is the moment before the signals and announcements of stage $d_j+1$. By then $f_k$ has been announced if $N_k\le d_j$; for $j\ge1$ this holds for $k=d_{j-1}$, and it always implies $k<d_j$. So, for $j\ge1$, at the beginning of block $j+1$ player~1's information consists of $f^{j-1}$, $T$ and the rest, which is a function $\iota_j$ of $f^j$; that of player~2 consists of $f^{j-1}$, $R$ and a function $\chi_j$ of $f^j$. After block $0$ Nature's draws and the announcements depend only on the past $f$, not on $T$ and $R$.

For $M\ge2$ let $\Gamma^{[M]}$ be the game in which, in addition, $(T,R)$ is told to both players at the beginning of block $M+1$, that is, together with the signals of stage $d_M+1$. By Theorem~\ref{bd:dead} it has a value: from stage $\max(N_k,d_M+1)$ on both players know $h_k$ and the signals of the stages up to $k$. We show that
\begin{equation}\label{bd:cut}
 \uval(\Gamma)\le\uval(\Gamma^{[M]})+\epsilon_M,\qquad\lval(\Gamma)\ge\lval(\Gamma^{[M]})-\epsilon_M,\qquad\epsilon_M=\sqrt{\frac{\log k_1}{2(M-1)}}+\sqrt{\frac{\log k_2}{2(M-1)}},
\end{equation}
where $k_1,k_2$ are the numbers of possible values of $T$ and $R$. (Strategies are extended arbitrarily to combinations of early signals and later information that are not possible.) The theorem follows with $M\to\infty$. By symmetry we prove the first inequality only.

Let $\tau$ be a strategy of player~2 in $\Gamma^{[M]}$. In $\Gamma$ she uses the following modification of $\tau$. She draws $K$ uniformly from $\{1,\dots,M-1\}$ and plays $\tau$ up to and including block $K$. At the beginning of block $K+1$ she draws $\hat R$ from a law depending on $(K,f^{K-1},\chi_K)$, and from now on she plays $\tau$ as if her early signals had been $\hat R$. At the beginning of block $K+2\le M+1$ she knows $f^K$, and she draws $\hat T$ from a law depending on $(K,f^K,\hat R)$. From block $M+1$ on she plays $\tau$ as if she had been told $(\hat T,\hat R)$. Such draws amount to drawing, once and for all, a pair of maps $(K,f^{K-1},\chi_K)\mapsto\hat R$ and $(K,f^K,\hat R)\mapsto\hat T$. There are finitely many such pairs. So we consider all modifications given by a law $\nu$ on these pairs; they form a finite-dimensional simplex. Write $\tau_\nu$ for them. The payoff $\E_{\sigma,\tau_\nu}u$ is affine in $\nu$, and it is affine in the mixed strategy of player~1, which by (K) is as good as $\sigma$. By the minimax theorem (one side is compact and finite-dimensional) $\min_\nu\sup_\sigma\E_{\sigma,\tau_\nu}u=\sup_\sigma\min_\nu\E_{\sigma,\tau_\nu}u$. Hence it suffices to find for every strategy $\sigma$ of player~1 in $\Gamma$ a $\nu$ with
\begin{equation}\label{bd:goal}
 \E_{\sigma,\tau_\nu}u\le\sup_{\sigma'}\E^{[M]}_{\sigma',\tau}u+\epsilon_M,
\end{equation}
where $\E^{[M]}$ refers to $\Gamma^{[M]}$.

Let $P$ be the law of $(T,R,f^{M-1})$ under $(\sigma,\tau)$; it is the same in $\Gamma$ and $\Gamma^{[M]}$. Let $\nu$ be such that $\hat R$ is drawn from $P(R\mid f^{K-1},\chi_K)$ and $\hat T$ from $P(T\mid f^K,R=\hat R)$ (arbitrary after null events). For $K\le M-1$ let $\sigma_K$ be the following strategy in $\Gamma^{[M]}$: follow $\sigma$ up to block $K$; at the beginning of block $K+1$ draw $\tilde T$ from $P(T\mid f^{K-1},\iota_K)$, play from now on as $\sigma$ would with the early signals $\tilde T$, and ignore the announcement of $(T,R)$.

Fix $K$. Suppose that from block $K+1$ on player~1 plays as $\sigma$ with early signals $t$, and player~2 as $\tau$ with early signals $r$ and with the announcement $(\hat t,r)$ in block $M+1$. Then the conditional law of $h_\infty$ given $f^K,t,r,\hat t$ is some kernel $\mathcal K(\cdot\mid f^K,t,r,\hat t)$, the same in all cases and not depending on the true $(T,R)$ otherwise, because after block $0$ Nature's draws and the announcements before block $M+1$ depend on the past $f$ only. In $\Gamma$ under $(\sigma,\tau_\nu)$, given $K$, the law of $(f^K,t,r,\hat t)$, where $t=T$, $r=\hat R$, $\hat t=\hat T$, is as follows. (Up to block $K$ the play has the law $P$. The draw of $\hat T$ uses $f^K$ and $\hat R$ only and $\hat T$ is not used before block $M+1$, so we may think of it as made at the beginning of block $K+1$.)
\[
 P(f^K)\;P(T=t\mid f^K)\;P(R=r\mid f^{K-1},\chi_K)\;P(T=\hat t\mid f^K,R=r).
\]
In $\Gamma^{[M]}$ under $(\sigma_K,\tau)$, where $t=\tilde T$, $r=R$, $\hat t=T$, it is
\[
 P(f^K)\;P(T=t\mid f^{K-1},\iota_K)\;P(R=r\mid f^K)\;P(T=\hat t\mid f^K,R=r).
\]
So the two expected payoffs differ by at most
\begin{multline*}
 \E_P\bigl\|P(T\in\cdot\mid f^K)-P(T\in\cdot\mid f^{K-1},\iota_K)\bigr\|\\
 +\E_P\bigl\|P(R\in\cdot\mid f^K)-P(R\in\cdot\mid f^{K-1},\chi_K)\bigr\|\le\sqrt{\tfrac12I_K}+\sqrt{\tfrac12J_K}
\end{multline*}
by the inequalities of Pinsker and Jensen, where $I_K=I(T;f^K\mid f^{K-1},\iota_K)$ and $J_K=I(R;f^K\mid f^{K-1},\chi_K)$ are conditional mutual informations under $P$, in natural units. As $\iota_K$ is a function of $f^K$, the chain rule gives $I_K\le I(T;f^K\mid f^{K-1})$, and $\sum_{K=1}^{M-1}I(T;f^K\mid f^{K-1})\le H(T)\le\log k_1$, since $f^K$ determines $f^{K-1}$. The same holds for $J_K$ and $R$. Averaging over $K$ and using the concavity of the square root we get
\[
 \E_{\sigma,\tau_\nu}u\le\frac1{M-1}\sum_{K=1}^{M-1}\E^{[M]}_{\sigma_K,\tau}u+\epsilon_M,
\]
which implies \eqref{bd:goal}. The modified strategy uses private randomization and memory, which is allowed by (K).
\end{proof}

\begin{corollary}\label{bd:renew}
Let $\Gamma$ be a game with finite signal sets that satisfies SEPM, and suppose that some bounded Borel payoff on $H_\infty$ has no value. Then for every $n_0$ there are a stage $n>n_0$, a player $i$ with opponent $j$, and a profile under which with positive probability player~$i$ never learns $\theta^j_n$, that is, the conditional law of $\theta^j_n$ given all signals of player~$i$ is not a point mass.
\end{corollary}
\begin{proof}
Otherwise there is $n_0$ such that under every profile all signals of the stages $n>n_0$ are functions of each player's own signals, almost surely. With Lemma~\ref{bd:sepm} the hypothesis of Theorem~\ref{bd:finite} holds.
\end{proof}
So it is no accident that a new secret bit is drawn in every round of the games of Sections~\ref{matrix:sec} and~\ref{sec:game}. Nor would it help to let the noise die out slowly:
\begin{corollary}\label{bd:summable}
Let $\Gamma$ be a game with finite signal sets that satisfies SEPM. Suppose that there are functions $\psi_n$ of the past states and actions such that the probability that $(\theta^1_n,\theta^2_n)\neq\psi_n(z_1,a_1,\dots,z_n)$ is at most $\delta_n$ after every history, with $\sum_n\delta_n<\infty$. Then every bounded Borel payoff on $H_\infty$ has a value.
\end{corollary}
\begin{proof}
Let $\epsilon>0$. By Lemmas~\ref{bd:sepm}, \ref{bd:unif} and \ref{bd:comp} we may pass, at the cost of $2\epsilon$ in $\uval-\lval$, to a game in which each $h_m$ is announced at some stage $N_m$. We may assume $\epsilon<1$. Choose $n_0$ with $\sum_{n>n_0}\delta_n\le\epsilon$ and replace the signals of the stages $n>n_0$ by $\psi_n$; the players still remember their own actions, and no signals become possible that were not possible before, since $\delta_n\le\epsilon<1$ for $n>n_0$. By a coupling this changes the payoff of every profile by at most $\epsilon$, so $\uval-\lval$ changes by at most $2\epsilon$. In the new game $h_\infty$ and all signals of stages $n>n_0$ are eventually learned, and Theorem~\ref{bd:finite} applies. So $\uval-\lval\le4\epsilon$ in $\Gamma$.
\end{proof}

\subsection{Moments of common knowledge}
The second condition concerns the play only. The noise may be correlated and may stay private for ever, but at infinitely many moments nothing is pending.
\begin{theorem}\label{bd:cuts}
Let $\Gamma$ be a game of Definition~2.10 of \citet{arieli} with finite signal sets. Suppose that for every $n_0$ and $\delta>0$ there is $n\ge n_0$ such that $h_n$ can be estimated at stage $n+1$ with error $\delta$. This is the case, for example, if there are infinitely many $n$ such that both players know $h_n$ when stage $n+1$ begins. Then $\lval=\uval$ for every Borel $u:H_\infty\to[0,1]$.
\end{theorem}
\begin{proof}
Let $\epsilon>0$. Choose $n_1<n_2<\cdots$ such that $h_{n_i}$ can be estimated at stage $n_i+1$ with error $\epsilon2^{-i}$. By Lemma~\ref{bd:comp} it is enough to show that the game $\Gamma'$ in which $h_{n_i}$ is announced to both players before the move of stage $n_i+1$, for every $i$, has a value. Put $n_0=0$, let block $i\ge1$ be the set of stages $n_{i-1}<n\le n_i$, and write $h^i=h_{n_i}$. Let $A(h^{i-1})$ and $B(h^{i-1})$ be the finite sets of pure plans of the two players for block $i$ that depend only on their own signals and actions of this block (there is one such set for each $h^{i-1}$). Since Nature's draws depend on past states and actions only, $h^{i-1}$ and a pair of plans $(\alpha,\beta)$ determine the law $p(\cdot\mid\alpha,\beta)$ of $h^i$.

Apply Lemma~\ref{bd:martin} to the tree of the possible histories $h^0,h^1,\dots$ and to $F=u$. It gives $v$ and, for $\eta>0$, laws $x^*(h)\in\Delta(A(h))$. Let player~1 draw at the beginning of block $i$ a plan from $x^*(h^{i-1})$, independently of everything else, and follow it. Let player~2 use any strategy in $\Gamma'$; we may assume that her private randomization has been carried out before the game and is contained in $\mathcal F_0$, so that it is pure given $\mathcal F_0$. Let $\mathcal F_i$ be generated by $\mathcal F_0$, by $h^i$ and by all signals up to stage $n_i$. Given $\mathcal F_{i-1}$ her behavior in block $i$ is a plan $\beta\in B(h^{i-1})$ that is $\mathcal F_{i-1}$-measurable, although it may depend on her old signals. The draws of Nature in block $i$ and the plan of player~1 depend on $\mathcal F_{i-1}$ through $h^{i-1}$ only. So the condition of Lemma~\ref{bd:martin}(a) holds, and $\E u\ge v-\eta$. Hence $\lval(\Gamma')\ge v-\eta$, and similarly $\uval(\Gamma')\le v+\eta$.
\end{proof}
The theorem covers, for instance, games in which signals are private and noisy but all states and actions are announced at stages $n_1<n_2<\cdots$ fixed in advance. For games in which the past states and actions are public at every stage it is due to \citet{martin1998} and \citet{maitra}. \citet[Theorem~8]{gimbert} prove that a value exists for every Borel payoff if both players receive the same signal at every stage and this signal contains the actions; the state may then stay unknown to both. Here the signals may be private, but the past states and actions become known to both players from time to time. Theorem~\ref{bd:cuts} does not assume SEPM.

\begin{remark}[Countable signal sets]\label{bd:count}
Theorems~\ref{bd:learn}, \ref{bd:finite} and \ref{bd:cuts}, for payoffs on $H_\infty$, and Corollary~\ref{bd:renew} hold for countable signal sets as well. Let $\epsilon_n>0$ with $\sum\epsilon_n\le\epsilon\le\frac12$. For every $n$ and every history $h$ of states and actions choose a finite set $\Phi_n(h)$ of signal pairs with $\eta_n(h)(\Phi_n(h))\ge1-\epsilon_n$, and let $\Gamma'$ be the game in which the pair is drawn from $\eta_n(h)$ conditioned on $\Phi_n(h)$. For every profile the law of the enlarged play in $\Gamma'$ is within $\epsilon$ of that in $\Gamma$, and it has a density of at most $\prod(1-\epsilon_n)^{-1}\le2$ with respect to it. So $\lval$ and $\uval$ change by at most $\epsilon$, facts that are learned almost surely in $\Gamma$ are learned almost surely in $\Gamma'$, and errors of estimation are at most doubled. In $\Gamma'$ only finitely many signals are possible at each stage. (Lemma~\ref{bd:sepm} does not need finite signal sets.) We do not know whether the theorems hold for uncountable signal sets without further assumptions.
\end{remark}

\subsection{The authenticated-bit game seen from here}\label{bd:back}
\paragraph{Which step fails.} In $\Gamma_m$ player~2 is told the actions and nothing else, and player~1 is told the actions after at most five stages. So (R1) and (R2) hold with the roles of the players exchanged and with $w_n=a_n$: player~1 eventually knows whatever player~2 has been told, and player~2 knows the play. By Proposition~\ref{bd:resp} there is for every $\epsilon>0$ a continuous map $R:\mathcal X\to\mathcal Y$ with $\E_{x,R(x)}u\le\lval+\epsilon$ for all $x$. In the original roles (R2) holds, but (R1) fails: player~2 never learns the bits $n_j$. The step that breaks is the use of (R1) in Step~2 of the proof of Proposition~\ref{bd:resp}. Construct the auxiliary tree with numbers $D_m$ that satisfy (R2), for instance $D_m=m+5$. There player~2 declares her table for a stage $t$ knowing player~1's signals of the stages up to $\rho(t)$, and a good strategy $M$ in the tree uses this knowledge (as soon as $\rho(t)\ge3$ she can play $B$ if and only if $n_0=0$). In $\Gamma_m$ she cannot replay $M$. The step cannot be repaired. If there were a continuous $S:\mathcal Y\to\mathcal X$ with $\E_{S(y),y}u\ge\uval-\epsilon$ for all $y$ and some $\epsilon<\uval-\lval$, then a fixed point of $(S,R)$, with $R$ chosen for a small enough error, would give a contradiction. The other theorems do not apply either: the play $\omega$, which contains the bits $n_j$, is not eventually learned by player~2; the undisclosed signals do not stop at any stage $n_0$ and their entropy is unbounded, so that Theorem~\ref{bd:finite} and the bound \eqref{bd:cut} give nothing; and at every stage from the third on some $(r_j,w_j)$ has not been disclosed to player~1 and, if player~2 has drawn it uniformly, he cannot estimate it with small error.

\paragraph{The effect of disclosure.} Let $\Gamma_{m,L}$ be the game $\Gamma_m$ with the only change that player~2 is told $n_j$ before her move of round $j+L$, for all $j\ge0$, where $L\ge1$ is fixed. (This is a game of Section~\ref{bd:model}; in the terminology of Arieli and Levy the $n_j$ are now states.) Now all signals are eventually disclosed, and by Theorem~\ref{bd:learn} there is a value. It satisfies
\[
 \tfrac12\le\mathrm{val}(\Gamma_{m,L})\le\tfrac12+\tfrac\kappa3\qquad\text{for all }L,
\]
while $\lval(\Gamma_m)=\frac7{12}+\frac\kappa6$ by Proposition~\ref{prop:sharp}. Indeed, let player~1 announce honestly, with $t_1=A$ if $n_0=1$ and $t_j=C$ otherwise. If $n_0=1$ the payoff is $1$ or $\frac34$, so the expected payoff is at least $\frac23\cdot\frac34=\frac12$. Conversely, let player~2 choose all $r_j,w_j,w'_j$ uniformly and independently, and let $b_j=C$ for all $j$, except that $b_L=B$ if $n_0=0$. If $n_0=1$ the payoff is at most $\frac34$. If $n_0=0$, some round $T\le L$ is a stop or has an invalid announcement; the payoff is $0$ if all announcements are honest, and otherwise it is $0$ with conditional probability at least $1-\kappa$ by Lemma~\ref{lem:lie}, whose proof is not affected by the dependence of the $b_j$ on $n_0$. So the expected payoff is at most $\frac23\cdot\frac34+\frac13\kappa$. Since $\kappa<\frac12$, we have $\frac12+\frac\kappa3<\frac7{12}+\frac\kappa6$. Thus for every $m\ge2$ a disclosure of the noise after a delay of $L$ rounds, however large, leads to a value that stays below the lower value of the game without disclosure, by at least $\frac1{12}-\frac\kappa6$. The lower and upper values are not continuous at $L=\infty$.

\paragraph{The overlapping-matrix game.} The same holds in the game of Section~\ref{matrix:sec}. There the fresh bits $I_t$ of player~1 are never disclosed to player~2, in accordance with Corollary~\ref{bd:renew}. If $I_t$ were told to player~2 after a fixed number of rounds, all signals would be functions of facts that both players learn, and the game would have a value by Theorem~\ref{bd:learn}.

\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this text was carried out by the author with the use of three AI systems,
\mbox{Astra~6.3} (OpenAI), and \mbox{Claude Fable~5.2} and \mbox{Claude Opus~5.6} (Anthropic), along with his own AI modeling tool,
Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under
the author's direction and step-by-step guidance. The author chose the problem, directed the work at each
stage, decided which results to pursue and set the standards of verification. Under that direction the
results, their proofs, the programs, the Coq files and the first version of the text were obtained with Astra. Separate checks were then made with
\mbox{Claude Fable~5.2} and \mbox{Claude Opus~5.6}. The text was read completely in six parts, each by one critical reader, who held the constructions against the definitions of \citet{arieli}. The readers found no proof step that fails and no place where a construction leaves that model. The readings led to corrections. The model with states and the condition of perfect recall were defined in full, and the hypothesis on the kernels was added to Theorem~\ref{bd:finite}. Proposition~\ref{matrix:monitor} was extended to the family of games of Section~\ref{matrix:variant}. A sentence that claimed, without proof, that other games have a larger gap was removed from Corollary~\ref{matrix:sup}. The account of the proof of Arieli and Levy in Section~\ref{sec:disc} was corrected, and two sentences of Appendix~\ref{mod:sec}, on the disclosure delay and on what the signals contain, were replaced. The conditioning in Lemmas~\ref{matrix:risk}, \ref{matrix:reference} and~\ref{mod:lem:branch} was made explicit. A search of earlier work led to further credits. The programs were read and run again and reproduced the stored output, and the Coq files were compiled again. The programs check finite identities only, and the Coq files cover the authenticated-bit construction only.
The author has read the statements of the results and followed the overall structure of the proofs, but
has not checked every argument line by line. The author is responsible for the content and for any errors. The results have not yet been peer
reviewed.\par}

\textbf{Status of the claims:} All numbered statements are proved in the text. The authenticated-bit construction (Theorem~\ref{th:intro}, with the values of Theorem~\ref{th:main} and Proposition~\ref{prop:sharp}) also has a formal proof in Coq, with the limits stated below. All other results have no formal proof: the matrix construction with Theorem~\ref{th:matrix}, the family of parameters, the constructions with modular and with branching keys, and all determinacy theorems. The programs check finite identities, not the infinite games, and no statement rests on them. Taken from earlier work are the outside theorems named at the beginning of Section~\ref{bd:sec}, the minimax theorem of \citet{fan}, and the theorem of \citet{arieli} for winning sets, which is used only for comparison. Not known: whether games with SEPM can have a larger gap than those given here, and whether the determinacy theorems hold for uncountable signal sets.

\textbf{What the Coq files state:} The files \prog{Main3.v} and \prog{Sharp3.v} contain formal proofs, for every $m\ge2$, that the three-valued authenticated-bit game with stage-dependent finite action sets has perfect recall, satisfies SEPM (Definition~2.6 of \citet{arieli}, for all pairs of profiles of behavioral strategies), has a payoff with values in $\{0,\frac12,1\}$ that is a pointwise limit of functions of finitely many actions, and has the exact lower and upper values of Theorem~\ref{th:intro}. For every pair of behavioral strategies the formal expectation is shown to exist and to be unique. Finiteness of the signal set is proved in \prog{Examples3.v} and the disclosure of all actions within five stages in \prog{Monitoring3.v}. The files \prog{Main.v} and \prog{Sharp.v} contain the corresponding proofs for the game $\Gamma_m$ of Section~\ref{sec:game}, whose payoff takes four values.

\textbf{The formal and the usual notions:} The formal definitions use weighted countable covers by cylinders in place of measures on infinite plays. That they agree with the usual notions is proved here and not in Coq, as follows. Consistent laws of finite histories extend to a unique probability measure on the space of infinite sequences over finite alphabets. Suppose that a nonnegative Borel payoff $u$ has a formal cover, that is, a sequence of nonnegative cylinder functions whose sum is at least $u$ on the legal histories and whose finite partial sums have expectation at most $a+\epsilon$. The legal histories have probability one, because behavioral strategies choose only actions of the current stage. So monotone convergence and pointwise domination on the legal histories imply that the ordinary expectation of $u$ is at most $a+\epsilon$. A second cover, of $1-u$, gives the opposite inequality. So if the formal expectation exists, it equals the ordinary one. A set is null in the formal sense, defined by countable covers with cylinders, if and only if its outer measure is zero: one direction is countable subadditivity, and the other follows from outer regularity and the decomposition of open sets into disjoint cylinders. A formal separating set of two laws need not be Borel, but the intersection of its open covers is a Borel null set that contains it, and the same holds for its complement; so the two laws are mutually singular in the usual sense. Conversely, a Borel separating set has such covers.

\textbf{What is not formalized:} The following is proved in the text only: the passage to ordinary measure theory just described; that the payoff is a Borel function, which follows from the formal statement that it is a pointwise limit of functions of finitely many actions; the padding that makes the action sets depend only on the player who moves (Corollary~\ref{cor:three}); and the reduction of Definition~2.12, with states and beliefs on Nature, to Definition~2.6 when there are no states. The formal model allows only finitely supported signal laws, not general standard Borel signal spaces; this is enough for the example. The disclosure delays are not part of the formal main theorem; they are separate lemmas in \prog{Monitoring3.v}. That the formal definitions express those of \citet{arieli} is a matter of reading.

\textbf{Compilation:} The 26 Coq files were compiled unchanged with Coq 8.20.1 on 25 December 2026, and \texttt{coqchk} accepts the compiled files. They contain no \texttt{Admitted} and no axiom of their own. The main theorems depend on three axioms of Coq's standard library: \prog{sig_not_dec} and \prog{sig_forall_dec} (classical real numbers) and \prog{functional_extensionality_dep}.

{\sloppy\textbf{Programs:} The folder \prog{replication} of the repository named on the first page contains programs in Python~3, which use the standard library only. The command \texttt{python3 -I replication/run\_all.py}, run from the repository root, runs them all and compares the result with the saved output \prog{replication/expected_output.txt}. They use exact rational arithmetic, except \prog{boundary/test_cut.py}, which uses floating-point numbers. The programs in \prog{matrix} check the missing-entry test of Lemma~\ref{matrix:maintain}, the guessing and lottery probabilities, and the arithmetic of the values in Section~\ref{matrix:sec}. Those in \prog{authentication} compute best replies and all pure strategies in truncations of $\Gamma_m$ and of the three-valued game with few rounds and $m\le3$, and check the disclosure delay of Lemma~\ref{lem:sepm} for up to seven rounds. Those in \prog{modular} check the cipher identities at small sizes and the constants of Appendix~\ref{mod:sec}. In \prog{boundary}, \prog{test_tree.py} checks formula~\eqref{bd:W} and the transfer of laws in the proof of Proposition~\ref{bd:resp} on 60 small random games, and \prog{test_cut.py} the inequality behind~\eqref{bd:cut} on 48 small random games. A game with a finite horizon has a value, so no program shows a gap. The folder \prog{replication/formal} contains the Coq files.\par}

\textbf{Earlier work:} The notion of eventual perfect monitoring, the theorem for Borel winning sets, the question for general payoffs in the deterministic case and the endurance games are due to \citet{shmaya}. Stochastic eventual perfect monitoring, the theorem for Borel winning sets, the example without a value under the weaker condition and the question answered here are due to \citet{arieli}. The theorem for deterministic monitoring and bounded Borel payoffs is from \citet{atashbar}; the proof of Theorem~\ref{bd:dead} follows its first proof. Lemma~\ref{bd:martin} follows \citet{martin1998}. Authenticated bits and their addition are due to \citet{nielsen}.
What this paper adds: the three constructions, with exact values for the first two and bounds for the third; the formal proof for the second; and Theorems~\ref{bd:dead}, \ref{bd:learn}, \ref{bd:finite} and~\ref{bd:cuts} with their corollaries.
The following were read, in the parts used here: \citet{arieli} in the author manuscript of 19 April 2015; \citet{shmaya}, \citet{gimbert}, \citet{castellon} and \citet{nielsen} in the arXiv versions; and Chapters~7 and~8 of \citet{solan} in the author's preprint of September 2025, not in the printed book. Of \citet{sorin1984} the abstract and the introduction were seen, and of \citet{sorin1985} the first page. \citet{rv2000}, \citet{arieli2011} and \citet{epsen} were seen only in abstracts or summaries, and the example of Rosenberg and Vieille is known only through other works. \citet{fan}, \citet{maitra}, \citet{martin1975} and \citet{martin1998} are cited for well-known theorems and were not opened again.

\appendix
\section{A construction with stochastic states}\label{mod:sec}
For comparison we give a separate mechanism, in which a player selects keys. It is not needed for the sharper result of Section~\ref{matrix:sec}. Here Nature generates physical random keys. In the first version the alphabets are finite at each stage but grow with the round, and every physical state and action is disclosed at most eight stages later. The branching version has fixed alphabets, but its rounds, and hence its disclosure delays in stages, grow. Neither version is state-free. We give bounds for the values, not the exact values.
\begin{theorem}[Modular keys]\label{mod:thm:main}
There exists a stochastic game with signals as in Definition 2.10 of \citet{arieli}, with a bounded Borel payoff on physical plays in place of the winning set, with finite state and action spaces at each stage, perfect recall, and deterministic eventual disclosure of every physical state and action, that satisfies strong SEPM (Definition 2.12) for every pair of admissible beliefs on Nature. Its payoff is a Borel function of the physical play and has range $\{0,1/3,1\}$. Its lower and upper values satisfy
\[
\frac{27}{56}\leq \lval \leq \frac{27}{56}+\frac{9}{14336},
\qquad
\frac47\leq\uval\leq\frac47+\frac{9}{14336}.
\]
Consequently,
\[
\uval-\lval\geq \frac{1271}{14336}>0.
\]
\end{theorem}
\subsection{The game}\label{mod:sec:construction}
Use rounds $t=1,2,\ldots$, each consisting of four consecutive sequential stages. Define
\[
 N_t=2^{t+10},\qquad M_t=2^{t+11}=N_{t+1}.
\]
Integers representing indices or keys are the residues $0,\ldots,N_t-1$ and $0,\ldots,M_t-1$, respectively. Each round begins with a fresh physical Nature state
\[
 K_t=(K_t^0,\ldots,K_t^{N_t-1}),\qquad K_t^j\ \text{iid uniform on }\mathbb Z/M_t\mathbb Z,
\]
independent of all prior randomizations. There is a private, signal-only target $T_t$, uniform on $\mathbb Z/N_t\mathbb Z$, freshly sampled and independent of the key vector and the past at each round. We write $W_t=K_t^{T_t}$; this is notation, not an additional physical state.

\paragraph{Private signals.}
At round 1 Max privately learns a type, expert with probability $p=4/7$ and novice otherwise, independent of all physical Nature states. The expert receives $(T_1,W_1)$; the novice receives neither. On the novice branch $T_1$ is also drawn, but nobody observes it. The type and target are sampled by the signal kernel; neither is a physical Nature state.

For every $t\geq2$, write $b_{t-1}$ for Max's physical selector last round, and put
\[
 R_t=K_{t-1}^{b_{t-1}}\in\{0,\ldots,N_t-1\}.
\]
Whatever the type, Max receives the ciphertext
\begin{equation}\label{mod:eq:cipher}
 C_t=(U_t,V_t)=\left(T_t+R_t\pmod{N_t},\quad W_t+R_t\pmod{M_t}\right).
\end{equation}
The old pad $R_t$ is interpreted as its integer representative in the second modular sum. The signal rule depends only on the physical current and previous key vectors and the previous physical selector, plus the fresh target randomization. In particular the signal kernel does not require access to any previous private signal, hidden type, or target.

\paragraph{Timing and disclosure.}
At the start of round $t$, both players receive the full physical record through round $t-2$. For $t=1,2$ this record is empty. Before its scheduled disclosure, a key vector enters the signals only through the expert's initial signal $(T_1,W_1)$ and through the ciphertexts \eqref{mod:eq:cipher}, which are sent to Max alone. Apart from these signals, the flags, the delayed records and the reminders of own actions, no signal carries information. Both players receive deterministic reminders of all their own previous actions at every stage. The exact stage schedule is:
\begin{center}
\begin{tabular}{p{0.095\linewidth}p{0.14\linewidth}p{0.31\linewidth}p{0.34\linewidth}}
\toprule
Stage&Actor&Nature and signals&Physical action\\
\midrule
$4t-3$&Max&Draw $K_t$; give private signal and delayed record&Selector $b_t\in\mathbb Z/N_t\mathbb Z$, flag $L$ or $R$\\
$4t-2$&Min&Dummy state; show Max's current flag&Flag $L$ or $R$\\
$4t-1$&Max&Dummy state; show Min's current flag&Report $z_t\in\mathbb Z/M_t\mathbb Z$\\
$4t$&Min&Draw $J_t\in\{0,1\}$ independently, $\Prb(J_t=1)=3/4$&Dummy action\\
\bottomrule
\end{tabular}
\end{center}
The coin is generated after the report, and no current correctness feedback is sent. Min need not observe the selector until delayed disclosure. All observations of flags and own action reminders are deterministic functions of the corresponding physical history. The game continues through all rounds, using the specified kernels even after the payoff has become fixed. All reports, including ignored ones, and every coin and key vector are eventually disclosed.

\paragraph{Payoff.}
Let $T^\star$ denote the first round in which either player chooses flag $R$ (or $\infty$ if neither does). Max is the first stopper in a round in which Max chooses $R$, regardless of Min's flag in the same round. Min is first if Max chooses $L$ and Min chooses $R$. If $T^\star=t<\infty$, set
\[
 u=
 \begin{cases}
 0,&z_t\ne K_t^{b_t},\\
 1,&z_t=K_t^{b_t}\ \text{and Min first stops},\\
 J_t,&z_t=K_t^{b_t}\ \text{and Max first stops}.
 \end{cases}
\]
If $T^\star=\infty$, set $u=1/3$. Reports in rounds with both flags $L$ have no payoff effect, and later play cannot alter the first-stop payoff. The range is $\{0,1/3,1\}$. For each $t$, the first-stop payoff is a cylinder function of the physical states and actions through that round. The never-stop event is a countable intersection of cylinder events. Hence $u$ is Borel.

\begin{lemma}[Strong SEPM and perfect recall]\label{mod:lem:sepm}
The construction satisfies Definitions~2.10 to~2.12 of \citet{arieli} and perfect recall (their Assumption~2.2).
\end{lemma}
\begin{proof}
Each physical state space and action set in the displayed schedule is finite. All signals at a given stage have finite alphabets; their countable disjoint union is a standard Borel space. Nature's state law and the signal pair kernel are functions of the current physical prefix and do not depend on past signals. The explicit own-action reminders give perfect recall, including on any admissible Nature belief.

For either player, reading the delayed records at the starts of successive rounds gives every finite physical prefix. Recovering a fixed physical coordinate is a measurable operation on the signal tape; these coordinate maps produce a Borel decoder $D_i$ on legitimate signal sequences. It may be defined arbitrarily elsewhere. For every admissible Nature belief and every strategy profile, $D_i(S_i)=H$ almost surely (indeed on every legal path). If physical laws of two profiles with possibly different Nature beliefs are mutually singular, let $B$ be a Borel physical event having probability one under the first and zero under the second. The signal event $D_i^{-1}(B)$ has the same two probabilities. Thus each pair of signal laws is mutually singular. This is strong SEPM.
\end{proof}

\subsection{Knowledge and concealment of the current key}\label{mod:sec:key}
\begin{lemma}[Expert knowledge and waiting-law identity]\label{mod:lem:expert}
The expert has an admissible strategy that always selects $b_t=T_t$ and knows the selected key before making a report. Moreover, against any fixed Min strategy, the physical live history generated by expert waiting with these selectors and the history generated by novice waiting with fresh uniform selectors have the same law, provided both use the same constant report on rounds with both flags $L$.
\end{lemma}
\begin{proof}
The expert knows $(T_1,W_1)$, selects $T_1$, and knows $R_2$. If the selected key last round is known, the two modular sums in \eqref{mod:eq:cipher} can be inverted, identifying $T_t$ and $W_t$. The expert therefore selects $T_t$ and remembers $W_t=K_t^{b_t}$, regardless of whether either player stops.

Conditional on the whole earlier physical history and the current $K_t$, the fresh $T_t$ is uniform. Thus the expert's physical selector is uniform, independent of the fresh vector and conditional on the earlier physical history. So is the novice's prescribed independent uniform selector. The waiting flags of Max agree in the two strategies. Because Min's observations consist only of the specified physical information and own recall, the conditional law of Min's actions agrees. On every live round with both flags $L$, prescribe the same fixed report, say 0; the Nature coin has the same law. Induction gives identity of the laws of all finite live physical records, including Min's first stopping date. It is essential here that the expert does not report its key on a live $L,L$ round. Such a report would subsequently be public and could reveal information about the type.
\end{proof}

\begin{lemma}[Novice bound]\label{mod:lem:novice}
Fix any behavioral strategy of Max and condition on the novice initial signal. Against either of the deterministic Min strategies used below (never stop, or stop at a designated round if no earlier stop), the probability of making a correct report at the first stopping round is at most
\[
 \delta=\sum_{t\geq1}\frac1{N_t}+\sum_{t\geq1}\frac1{M_t}
 =\frac3{2048}.
\]
\end{lemma}
\begin{proof}
The proof uses deferred sampling of independent coordinates of a finite random vector. This is an analytical representation of the actual law, not a modification to its information structure.

Call round $t$ a hit if $b_t=T_t$. Consider live rounds until a first hit. Condition on the novice type, on independent random seeds representing Max's behavioral choices, and on no earlier hit. This is legitimate for arbitrary behavioral strategies since their finite choices can be sampled using independent uniforms; the signals do not reveal the private seeds. At the initial round $T_1$ is an unobserved independent uniform index under the novice signal and the novice has no key information. Hence the first selector hits with probability $1/N_1$. If the selector misses, its selected coordinate has not been revealed.

For the inductive step, enlarge the analysis history at the beginning of round $t$ to include all physical key vectors through $t-2$, earlier targets and target keys through $t-1$, the observable earlier decisions, flags, reports and revealed coins, and Max's independent random seeds. In particular, do not reveal any other coordinates of $K_{t-1}$, including $K_{t-1}^{b_{t-1}}$. Reveal the target coordinate even if it was not actually known by the novice; this is only for the conditional-independence proof. On the event of no prior hits, the last selected coordinate was not used in the previous ciphertext. Previous adaptive selector, reporting and stopping choices, and the deterministic Min actions, were functions of the data already generated without that coordinate. The selected pad $R_t$ is therefore still uniform on $M_{t-1}=N_t$ residues and independent of the enlarged pre-cipher history. Disclosing older vectors at the beginning of $t$ cannot reveal this coordinate of the immediately preceding vector.

To see the current cipher explicitly, conditional on this history let $R,T,W$ be the pad, fresh target and its key. These are mutually independent; $R,T$ are uniform on $N=N_t$ residues, and $W$ is uniform on $M=M_t$ residues. For every $u\in\mathbb Z/N\mathbb Z$, $v\in\mathbb Z/M\mathbb Z$, $j\in\mathbb Z/N\mathbb Z$,
\[
 \Prb(U_t=u,V_t=v,T=j\mid\text{pre-cipher information})=\frac{1}{N^2M}.
\]
Indeed fixing $j,u$ specifies the old pad $R=u-j$ modulo $N$ and fixing $v$ then specifies one value of $W$ modulo $M$. Thus $T_t$ remains uniform even given both ciphertext components. Every admissible adaptive selector hits with conditional probability exactly $1/N_t$ while the no-hit and live events persist.

On the event of a current miss, reveal $T_t$ and its key, and even the old pad, in the analysis filtration. None of the unused coordinates of $K_t$ have entered any observed signal. We may generate these coordinates independently only after the selector has been chosen. In particular $K_t^{b_t}$ is still uniform on $M_t$ residues and independent of the information available for the report, including the ciphertext, selector, and the Min flag under either deterministic Min policy. There is no observation of current $K_t$ or any correctness feedback before the report. Consequently a correct report on a miss has conditional probability at most $1/M_t$. The same deferred-sampling argument establishes the inductive hypothesis for the next round if play remains live. The latest selected unused coordinate remains uniform until the next ciphertext, even as earlier vectors and target information are disclosed. The induction never conditions on correctness of an ignored report.

The event of a correct report at the first stopping round is contained in the union of a hit before or at that round and a correct report on a no-hit miss in some live round. The conditional bounds above give unconditional bounds on the events of the first hit and of a correct report on a no-hit miss; summing over the rounds gives the stated bound. No assumption of independent stopping dates, stationary policies, or finite-horizon deviations is made.
\end{proof}

\subsection{The value bounds}
Write $p=4/7$, $a=3/4$, and $c=1/3$. We first exploit the fact that Min cannot distinguish two specified waiting policies, then show that a minimizing response to a given Max strategy can instead use the distribution of its stopping time.

\subsubsection{Lower bound on the upper value}
Fix any complete Min behavioral strategy $\tau$. In the common waiting law of Lemma~\ref{mod:lem:expert}, let
\[
 r_N=\Prb(\text{Min first chooses }R\text{ in one of rounds }1,\ldots,N),\qquad r=\lim_N r_N.
\]
Choose a Max strategy depending on its initial private type. The expert waits through round $N$ (unless Min stops), then chooses $R$ in round $N+1$ if still live. The novice waits forever with independent uniform selectors. Both use dummy reports when both flags are $L$; the expert reports the exact key after a first stop. This strategy is legal whether or not $\tau$ uses arbitrary history-dependent randomization.

For the expert, a Min stop through $N$ yields payoff one, otherwise the expert stops for a correct report at $N+1$ and the fresh coin has expected value $a$. Thus its expected payoff is $r_N+a(1-r_N)$. The novice receives at least $c$ on the event Min never stops, whose probability in its waiting law is $1-r$, and otherwise a nonnegative payoff. Using the common waiting law,
\[
 \sup_\sigma \E_{\sigma,\tau}u
 \geq \lim_{N\to\infty}\{p[r_N+a(1-r_N)]+(1-p)c(1-r)\}
 =p,
\]
where the last equality uses $p(1-a)=(1-p)c=1/7$. The strategy choice may depend on the fixed Min strategy, as required by the order $\inf_\tau\sup_\sigma$. Since $\tau$ was arbitrary,
\begin{equation}\label{mod:eq:upperlower}
 \uval\geq\frac47.
\end{equation}

\subsubsection{Upper bound on the lower value}
Fix an arbitrary Max strategy $\sigma$. First let Min always choose $L$. Conditional on expert type let $\gamma$ be the probability that Max ever chooses $R$. On a finite Max stop its expected payoff is at most $a$ (the coin is generated after the report); on perpetual play its payoff is $c$. For a novice, the expected payoff is at most $c+\delta$ by Lemma~\ref{mod:lem:novice}. Set $\Delta=(1-p)\delta=9/14336$. Then
\[
 \E_{\sigma,\text{never }R}u\leq c+p\gamma(a-c)+\Delta
 =\frac13+\frac5{21}\gamma+\Delta.
\]
Alternatively let Min wait through round $N-1$ and choose $R$ in round $N$ if still live. Since Max acts before Min in each round, all histories up to and including Max's flag in round $N$ agree in law with the never-stop Min policy. Conditional on expert type let $\gamma_N$ denote the probability of a Max stop by that time under never-stop Min; $\gamma_N\uparrow\gamma$. On these paths the expert's expected payoff is at most $a$. On the remaining paths Min stops first and the payoff is at most one. There are no perpetual paths, and the novice's expected payoff is at most $\delta$. Therefore
\[
 \E_{\sigma,\text{Min stops at }N}u
 \leq p[1-(1-a)\gamma_N]+\Delta
 \longrightarrow \frac47-\frac17\gamma+\Delta.
\]
These are two admissible minimizing strategies, the second along a sequence of deterministic stopping dates, so
\[
 \inf_\tau\E_{\sigma,\tau}u
 \leq \Delta+\min\left\{\frac13+\frac5{21}\gamma,\ \frac47-\frac17\gamma\right\}.
\]
The increasing and decreasing affine functions intersect at $\gamma=5/8$ and their common value is $27/56$. This bound is uniform over the arbitrary Max strategy. We have proved
\begin{equation}\label{mod:eq:lowerupper}
 \lval\leq\frac{27}{56}+\Delta.
\end{equation}
The two bounds differ by $5/56-\Delta=1271/14336$.

\subsubsection{The remaining bounds}
The other directions establish the intervals in Theorem~\ref{mod:thm:main}. Under Min never stopping, the expert's expected payoff is at most $a$ and the novice's is at most $c+\delta$, so $\uval\leq pa+(1-p)c+\Delta=4/7+\Delta$.

Max can guarantee $27/56$ as follows. If expert, use an independent private coin to choose $R$ immediately in round 1 with probability $5/8$; otherwise wait forever with expert selectors. The novice always waits with uniform selectors. In both waiting modes use the same fixed ignored reports. The immediate expert stop has unconditional probability $p(5/8)=5/14$ and expected contribution $(5/14)a=15/56$. Conditional on no such stop, which has probability $9/14$, the expert fraction is
\[
 \frac{p(1-5/8)}{1-p(5/8)}=\frac13.
\]
By Lemma~\ref{mod:lem:expert} Min cannot distinguish the two remaining waiting policies by their physical histories. If Min stops with conditional probability $r$ in this common live law, the expert's contribution there is at least $r/3$ and the perpetual contribution from both types is $c(1-r)=(1-r)/3$. (The novice's finite-stop payoff is nonnegative.) The conditional expected payoff is at least $1/3$ for all Min strategies. Its contribution is $12/56$, so Max guarantees $27/56$.

This completes the proof of Theorem~\ref{mod:thm:main}. The proofs do not depend on computation; the accompanying programs check the modular and rational identities at small sizes. We do not claim that the exact values are the end points of the displayed intervals.

\subsection{A fixed-finite-alphabet construction}\label{mod:sec:binary}
The preceding example already answers the question of Remark~2.17 of \citet{arieli}, whose model allows finite alphabets that depend on the stage. We now give a version with fixed finite alphabets, including the signal alphabet. Rather than serialize a single large ciphertext whose private target would have to persist across separate signal draws, we replace the growing modular keys with a branching family of binary keys. The construction has growing round lengths, but every stage uses at most two physical states and at most two actions.

\begin{theorem}[Fixed finite alphabets]\label{mod:thm:binary}
There is a game satisfying the conclusions of Theorem~\ref{mod:thm:main} with common fixed finite state, action and signal alphabets. Each physical state and action can be encoded by a bit. The value gap satisfies
\[
\uval-\lval\geq \frac5{56}-\frac37\left(\frac45\right)^{32}
>0.0889.
\]
The deterministic disclosure lag is two rounds, where the lengths of the rounds are predetermined finite numbers growing with time.
\end{theorem}

\subsubsection{The branching binary key protocol}
In an initial block 0 Nature draws $m_0=32$ independent fair physical pad bits; they are all hidden until the start of round 2. A single private signal tells Max either that the type is novice (probability $3/7$) or that the type is expert and gives the entire initial pad vector (probability $4/7$). With the initial length fixed at 32, this signal has a fixed finite alphabet, however large. It is the only type signal.

Fix a branching factor $B=3$ and put $m_t=3m_{t-1}$. Each pad bit from the previous block has exactly three child positions in the next block. Process the child positions in a fixed order. At each child $j$ of an old pad bit $P$, Nature draws a fresh independent pair of fair bits $(K_t^{j,0},K_t^{j,1})$ as physical states. The signal kernel draws a fresh uniform target $T_t^j\in\{0,1\}$ and sends to Max
\[
\big(T_t^j\oplus P,\ K_t^{j,T_t^j}\oplus P\big).
\]
Here $\oplus$ is addition modulo two. Max selects a bit $b_t^j$, and the new pad at that child is the selected physical key bit $K_t^{j,b_t^j}$. The signal kernel uses the previous physically selected parent key and the current physical pair, never earlier private signal values. It samples $T_t^j$ only once; we do not require a signal-only target to be remembered by Nature at any later stage.

Once all $m_t$ selectors in round $t$ are chosen, Max and Min choose flags in that order, with Min observing Max's flag. Max then sees Min's flag and reports a vector of $m_t$ bits. The report is correct only if it agrees with the entire selected-key vector. An independent Bernoulli $3/4$ coin is drawn after the report. The payoff and the first-stop priority are exactly as in Section~\ref{mod:sec:construction}; perpetual waiting pays $1/3$. No report correctness feedback is provided. Continue all rounds after termination, with payoff frozen.

To implement this with fixed alphabets, use a predetermined finite sequence of alternating stages for each round. Draw the initial pads and each later key pair as separate binary Nature states, with dummy actions; only after a child pair is generated send its two-bit ciphertext at the selector decision. Min takes dummy turns in between. After all selectors, send the flag reminders at their respective stages, serialize the vector report into consecutive Max bit decisions with dummy Min turns, and then draw the coin (one binary state with probabilities $3/4,1/4$, or two fair bits). At the start of round $t$ disclose all physical bits of block $t-2$ in a predetermined bitstream during dummy stages. Earlier disclosed blocks are remembered. No part of the preceding or current key block is released earlier. Every stage signal includes just the recipient's most recent own action (or a null symbol when not applicable); the cumulative signal tape therefore gives all earlier own actions, as Assumption 2.2 requires. The stage schedule and lengths are known, so no index of unbounded size is needed in a signal. The union of the initial expert-vector signal alphabet, the finite ciphertext/flag/disclosure tags and the bit-valued action reminders (products as needed) is a fixed finite standard Borel space. Dummy stages can have singleton action sets; alternatively they can permit both bits, ignored by the payoff and by all kernels other than the delayed disclosure. In that case the Max strategies used for the lower bounds on $\lval$ and $\uval$ play the fixed dummy bit $0$ for both types, and the Min strategies used for the upper bounds also play the dummy bit $0$. All dummy moves are also eventually disclosed.

Every physical block is finite and its entire physical record is eventually recovered by either player; the exact argument in Lemma~\ref{mod:lem:sepm} applies to every pair of profiles and admissible Nature beliefs. In particular, the target indices remain signal-only randomness, as in the first construction. A fixed finite private alphabet is compatible with the increasing complete-history disclosures because those disclosures are streamed one bit at a time at predetermined slots, not sent as one long symbol.

\subsubsection{A uniform bound via a supermartingale}
An expert knows every initial pad bit. It can decrypt each two-bit cipher, select its target and retain its selected key bit, thereby knowing every pad of the next generation. Its terminal report is always correct if it uses this policy. While both players wait it chooses these target bits and submits the fixed all-zero ignored report. A novice waiting policy instead chooses independent fair selector bits and submits the same ignored report. Conditional on all earlier physical choices and every current key pair, each expert target is fresh and uniform; hence the live physical laws are identical against arbitrary Min strategies. The preceding value comparisons therefore apply unchanged once we bound the probability of a correct novice report.

\begin{lemma}[Branching-pad novice bound]\label{mod:lem:branch}
Fix any behavioral strategy of Max and condition on the novice signal. Against Min either never stopping or stopping at a designated round, the conditional probability that play stops and the report in the first stopping round is correct is at most $(4/5)^{32}$.
\end{lemma}
\begin{proof}
Use the same independent-seed representation for Max as before and continue the game and all key generation beyond the first stop for purposes of defining random variables. A hit at coordinate $j$ means $b_t^j=T_t^j$. Let $U_t$ be the number of misses among the selected bits of generation $t$, with $U_0=32$ for the novice. We use an enlarged analytical filtration $\mathcal F_t$ at the end of each round. It contains Max's independent private strategy seeds, the actual observations and actions up to that round, all physical key vectors through round $t-1$, and all current target indices and values, selector bits, and hit/miss indicators. It also contains the current selected bits at hits (already target values). It excludes each current selected bit at a miss and does not include information about whether any report is correct. At block 0 it includes the novice's information and seed, not the initial pad bits.

By deferred independent sampling, conditional on $\mathcal F_t$, the $U_t$ selected bits at misses are independent and fair. Indeed, for a child miss the selected coordinate is exactly the coordinate not used in the child's ciphertext; no other observations, ignored reports, or deterministic Min flags introduce its value. Before the next block only older physical records are revealed. Adding the current unselected coordinates or earlier full vector disclosures at the next analysis boundary does not change this independence before the next ciphers. The proof below also inductively establishes the claimed conditional law.

Given $\mathcal F_{t-1}$, expose all the current ciphertext pairs. Each pair is uniform on $\{0,1\}^2$ conditional on the entire old pad vector: the target bit and the targeted key value are independent fresh fair bits. This statement holds jointly for all children, even when they share the same parent pad. Thus the unknown old pad bits (there are $U_{t-1}$) remain independent fair bits conditional on the current ciphertexts and the earlier analytical history. Conditional on these data and the seeds, the adaptive selector bits are fixed: the deterministic Min strategy and the prescribed observation timing supply no further current-key information. Conditioning on the entire current ciphertext tape for analysis is valid even though the novice sees the pairs sequentially.

For a child with parent pad $P$ and first ciphertext bit $c_1$, selecting $b$ amounts to guessing $P=b\oplus c_1$. For an unknown parent, the three guesses for its children contain $x$ guesses of one value and $3-x$ of the other. The number of misses contributed by this parent is consequently either $x$ or $3-x$, with equal probabilities. Conditional independence of the unknown pads gives independence across the groups of children. Put $\rho=4/5$. For each such parent,
\[
 \frac{\rho^x+\rho^{3-x}}2
 \leq \frac{1+\rho^3}2=\frac{189}{250}<\rho,
 \qquad x\in\{0,1,2,3\}.
\]
Let $\mathcal C_t$ be the ciphertexts of round $t$. Conditional on $(\mathcal F_{t-1},\mathcal C_t)$ the selectors are fixed and the unknown parents are independent, so the numbers of misses contributed by different unknown parents are independent, while a known parent contributes a factor at most one. Hence $\E[\rho^{U_t}\mid\mathcal F_{t-1},\mathcal C_t]\le(189/250)^{U_{t-1}}\le\rho^{U_{t-1}}$, and integrating over $\mathcal C_t$ gives
\begin{equation}\label{mod:eq:supermart}
 \E[\rho^{U_t}\mid\mathcal F_{t-1}]\leq\rho^{U_{t-1}}.
\end{equation}
In extending to $\mathcal F_t$, expose the old pads, current target indices and targeted values, and hit indicators. All selected coordinates at misses are unused independent coordinates, so they remain independent fair bits. The report vector and the terminating flags are functions of information preceding those unused coordinates. The coin is independently drawn afterward, so including it in $\mathcal F_t$ conveys no information about correctness. This completes the induction and makes the filtration increasing.

The first terminating round $\theta$ is a stopping time of this analytical filtration. Conditional on $\mathcal F_t$, on the event $\theta=t$, the report is fixed and the $U_t$ missed bits are independent and fair, so the report is completely correct with probability at most $2^{-U_t}$. Since $\rho\geq1/2$ and $\rho^{U_t}$ is a bounded nonnegative supermartingale by \eqref{mod:eq:supermart}, optional sampling at $\theta\wedge n$ gives
\[
 \Prb(\theta\leq n,\ \text{report correct})
 \leq \E[\one_{\{\theta\leq n\}}2^{-U_\theta}]
 \leq \E[\rho^{U_{\theta\wedge n}}]
 \leq \rho^{32}.
\]
Let $n$ increase. The left side tends to the probability of a correct terminal report. This proves the bound, including strategies that never stop on some paths.
\end{proof}

Use Lemma~\ref{mod:lem:branch} in place of Lemma~\ref{mod:lem:novice}. The expert waiting, late-stop and initial-type mixture arguments from the preceding value bounds are unchanged. The Max strategies above again guarantee $27/56$ and, against any fixed $\tau$, a payoff arbitrarily close to $4/7$; the Min strategies above give the same upper bounds with $\Delta$ replaced by $(3/7)\rho^{32}$. In particular,
\[
 \frac{27}{56}\leq\lval\leq\frac{27}{56}+\frac37\rho^{32},
 \qquad
 \frac47\leq\uval\leq\frac47+\frac37\rho^{32}.
\]
The gap lower bound in Theorem~\ref{mod:thm:binary} follows. Because $(4/5)^{32}<3/2048$, the bounds of Theorem~\ref{mod:thm:main} also hold for the fixed-alphabet example.

\end{document}